\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{patterns,calc}
\usepackage{etoolbox}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}

\setlist[enumerate,1]{label=\textup{(\arabic*)}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\st}[1]{\R\times #1}      
\newcommand{\F}{\mathcal{F}}          

\newcommand{\before}{\prec}           
\newcommand{\diam}{\operatorname{diam}}

\title[Closed manifolds from finite causal orders]%
{Recovering Closed Riemannian Manifolds\\ from Finite Causal Orders}
\author{Elazar Gershuni}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\\[3pt]{\normalfont\small Technion\\ \href{mailto:elazarg@gmail.com}{\texttt{elazarg@gmail.com}}}\endtrivlist}{}{\ClassError{amsart}{Could not patch the author block}{}}
\makeatother
\date{December 28, 2026}

\begin{document}

\begin{abstract}
Let $X$ be a connected closed Riemannian manifold, and let time run over it at the same rate everywhere, so that spacetime is $\R\times X$ with the product Lorentzian metric. We ask which finite partial orders occur as
the causal order of finitely many events, no two of them lightlike related, and show that the set of their isomorphism types determines $X$ up to scale. An inclusion is
enough with one exception: if $X$ is not a round sphere, and every finite order that occurs over $X$ also occurs over a closed manifold $Y$ of the same dimension, at least two, then $X$ and $Y$ are isometric up to a constant factor. For the round sphere this fails: every connected closed smooth manifold of the same dimension has a metric over which all
finite orders of the round sphere occur, and others as well.
\end{abstract}

\maketitle

\section{Introduction}

Which events of a spacetime can influence which others is a partial order on the set of
events. Hawking, King and McCarthy \cite{HKM76} and Malament \cite{Malament77} showed that this
order, given on all events at once, determines the spacetime up to a conformal factor, in
spacetime dimension at least three and under a mild causality condition. We ask
what can be learned from its finite pieces.

Let $X$ be a connected closed Riemannian manifold with distance $d_X$, and let time run at the
same rate everywhere in $X$. An event is a pair $(t,x)$ of a time and a place. A signal of unit speed that leaves $x$ at time $s$ reaches $y$ before time $t$ exactly when $t-s>d_X(x,y)$, and we then write
\[
  (s,x)\before(t,y).
\]
This is the chronological order of the product metric $-dt^2+h_X$ on $\st X$. A finite poset $P$ \emph{occurs} in $\st X$, or \emph{over} $X$, if there is a map $\phi$ from $P$ to the events such that $\phi(p)\before\phi(q)$ whenever $p<q$, and
such that elements that are not comparable go to events too far apart for a signal in either direction. In the language of order theory, $P$ embeds in the chronological order of $\st X$ (\cref{lem:strict}). Let $\F(X)$ be the set of isomorphism types of finite posets
that occur in $\st X$.\footnote{In the terminology of Fra\"iss\'e \cite{Fraisse00}, $\F(X)$ is the \emph{age} of this order.} Knowing $\F(X)$ means knowing, for every finite poset, whether it occurs,
and no more. We are not told where or when it occurs, or how often, or how the events that
realize one poset are related to those that realize another.

A finite poset can tell a circle from a line. The events over a circle form a cylinder, around which signals
run in both directions (\cref{fig:cylinder}). Take six elements $a_1,a_2,a_3$ and $b_1,b_2,b_3$
with $a_i<b_j$ for $i\ne j$ and no other relations. This poset occurs over a circle of length
three (\cref{fig:crown}): put the $a_i$ at time $0$ at three equally spaced places, and each $b_i$ at time $1$ at
the place opposite to $a_i$. The distance from $a_i$ to $b_j$ is $\frac12$ if $i\ne j$ and
$\frac32$ if $i=j$. The poset does not occur over a line. There
$(s,x)\before(t,y)$ means that both $t+x$ and $t-x$ increase. The three events $b_i$ are not
related, so if $t+x$ increases along $b_1,b_2,b_3$, in a suitable numbering, then $t-x$
decreases. Since $a_2$ is before $b_1$ and $b_3$, each of its two coordinates is smaller than
the corresponding coordinate of $b_2$. So $a_2\before b_2$, which was excluded. Posets of this shape are called crowns. Brightwell, Henson and Surya \cite{BHS08} noted that no crown with six or more elements occurs over a line, and that crowns occur over a circle.

\begin{figure}[ht]
\begin{tikzpicture}[font=\small,scale=1.1,>=stealth,event/.style={circle,fill,inner sep=1.4pt}]
  \draw (-1.4,0)--(-1.4,3) (1.4,0)--(1.4,3) (0,3) ellipse (1.4 and .36);
  \draw (-1.4,0) arc (180:360:1.4 and .36);
  \draw[dashed,gray] (1.4,0) arc (0:180:1.4 and .36);
  \foreach \s in {1,-1} {
    \draw[line width=1pt,domain=0:90,samples=40]
      plot ({1.4*sin(\x)*\s},{-.36*cos(\x)+.55+1.7*\x/180});
    \draw[line width=1pt,densely dashed,domain=90:180,samples=40]
      plot ({1.4*sin(\x)*\s},{-.36*cos(\x)+.55+1.7*\x/180});}
  \node[event,label=below:$p$] at (0,.19) {};
  \node[event,label=above:$q$] at (0,2.61) {};
  \draw[->,gray] (-2,.2)--(-2,2.7) node[above] {time};
  \node[below] at (0,-.42) {the circle $X$};
\end{tikzpicture}
\caption{The events over a circle $X$. Signals from $p$ run around the cylinder in both directions and meet
again at $q$, on the far side. Every event above the curve comes after $p$ in the order. Over a line the two
signals never meet.}
\label{fig:cylinder}
\end{figure}

\begin{figure}[ht]
\begin{tikzpicture}[x=2.1cm,y=1.5cm,font=\small]
  \draw[dashed,gray] (0,-.25)--(0,1.25) (3,-.25)--(3,1.25);
  \draw[gray!60] (0,0)--(3,0) (0,1)--(3,1);
  \node[left] at (0,0) {$t=0$}; \node[left] at (0,1) {$t=1$};
  \foreach \i/\x in {1/.5,2/1.5,3/2.5} {\coordinate (a\i) at (\x,0);}
  \coordinate (b1) at (2,1); \coordinate (b2) at (3,1); \coordinate (b2') at (0,1); \coordinate (b3) at (1,1);
  \draw (a1)--(b3) (a1)--(b2') (a2)--(b1) (a2)--(b3) (a3)--(b1) (a3)--(b2);
  \foreach \i in {1,2,3} {\fill (a\i) circle (1.6pt) node[below=2pt] {$a_\i$};}
  \fill (b1) circle (1.6pt) node[above=2pt] {$b_1$};
  \fill (b2) circle (1.6pt) node[above=2pt] {$b_2$};
  \fill (b2') circle (1.6pt) node[above=2pt] {$b_2$};
  \fill (b3) circle (1.6pt) node[above=2pt] {$b_3$};
\end{tikzpicture}
\caption{Six events over a circle of length three, cut open along the dashed line. A segment
joins $a_i$ to $b_j$ if a signal from $a_i$ arrives before $b_j$. This order does not occur over a
line.}
\label{fig:crown}
\end{figure}

What finite posets cannot tell is the size of $X$, because multiplying all times and distances
by the same number does not change the order. We call two closed Riemannian manifolds
\emph{similar} if one is isometric to the other after all distances are multiplied by one
positive constant. Our main result is that nothing else is lost.\footnote{Formal proof of \cref{thm:main,thm:inclusion} and the first part of \cref{thm:sphere}: \href{https://github.com/elazarg/physical-memory/blob/94564b37495b27e2e6605faa09e7675fc4396b02/FiniteCausalOrders/Proofs.lean}{\nolinkurl{https://github.com/elazarg/physical-memory/blob/94564b3/FiniteCausalOrders/Proofs.lean}}}

\begin{theorem}\label{thm:main}
Let $X$ and $Y$ be connected closed Riemannian manifolds of positive dimension. Then
\[
  \F(X)=\F(Y)\quad\Longleftrightarrow\quad X\text{ and }Y\text{ are similar}.
\]
\end{theorem}

For example, finite orders distinguish lens spaces that are not isometric although the Laplacian has the same spectrum on them \cite{Ikeda80}. The dimensions of $X$ and $Y$ are not assumed to agree. The theorem needs the whole set $\F(X)$:
for no $n$ do the posets with at most $n$ elements suffice for all pairs of manifolds
(\cref{rem:nobound}).

It is natural to ask whether equality can be replaced by an inclusion. For manifolds of the same dimension it can, with one exception.

\begin{theorem}\label{thm:inclusion}
Let $X$ and $Y$ be connected closed Riemannian manifolds of the same dimension $d\ge2$. If
$\F(X)\subseteq\F(Y)$, then $X$ and $Y$ are similar, or $X$ is similar to the round sphere $S^d$.
\end{theorem}

The round sphere is a true exception. Every finite set of events over it can
be moved by conformal maps of $\st{S^d}$ until all of its places are as close as we like to one
great circle. If this is done with care, the order does not change when the metric is enlarged by a term that vanishes to high order
along the circle.

\begin{theorem}\label{thm:sphere}
On every connected closed smooth manifold $M$ of dimension $d\ge2$ there is a Riemannian
metric of variable curvature for which $\F(S^d)\subsetneq\F(M)$, where $S^d$ is the round
sphere. For $M=S^d$ the metric can be chosen real analytic and arbitrarily close to the
round one in the $C^\infty$ topology.
\end{theorem}

\Cref{thm:main} follows from \cref{thm:inclusion} and a statement about the dimension: an inclusion $\F(X)\subseteq\F(Y)$ implies $\dim X\le\dim Y$. We prove this with the Borsuk--Ulam theorem.

To prove \cref{thm:inclusion}, we exhaust a countable dense set of events of $\st X$ by finite sets.
Each of them can be placed in $\st Y$ with the same strict order, and we would like to pass to a
limit. The placements of different finite sets need not be related to each other, but a
diagonal argument gives a limit map on the dense set. The difficulty is that strict relations may
degenerate. A poset that occurs in Minkowski space occurs in arbitrarily small regions of every
$\st Y$ of the same dimension. So the placements of such a poset may shrink, and we have to exclude
that in the limit an open region of $\st X$ is sent to one point or into one light ray. We first
show that nothing else can go wrong. If countably many chosen relations
$(s,y)\before(t,y')$ keep a positive \emph{margin} $t-s-d_Y(y,y')$ in the limit, then the limit
map extends to a conformal isometry, and $X$ and $Y$ are similar (\cref{thm:criterion}).

Suppose then that an open region of $\st X$ does collapse. We choose in the region two finite nets of events, one a
little later than the other, and consider the events between them (\cref{fig:scales}). Among nearby pairs of events of $\st Y$ between which the images of both nets lie, choose
one whose Lorentzian distance is nearly as small as possible, and magnify $\st Y$ so that this
distance becomes one. Near a light ray the magnified metrics converge to a plane wave, as in
Penrose's limit \cite{Penrose76}. Because the distance was nearly minimal, the magnified
placements do not collapse again, and the region of $\st X$ is conformal to a piece of the plane
wave. Wherever the Weyl tensor of a plane wave is not zero, it distinguishes one null
direction. But $\st X$ can be reflected in time at every event, and a reflection preserves no null
direction. So the region is conformally flat, and the curvature of $X$ is constant there. This
rules out collapse wherever the curvature varies. If the curvature of $X$ is constant on some region but not everywhere, suppose that this region collapses. Light from it reaches places where the curvature varies, and near these the limit map is already known to be injective and open. Comparing the two shows that the
limit map is constant on a part of the region, and then that it sends an open set of events into one light cone, which is impossible.

If the curvature of $X$ is constant everywhere, the Weyl tensor gives no information. Then we use that light which spreads from a place $x$ meets again. Unless $X$ is a round sphere, every geodesic from $x$ is a shortest path until it reaches a place that is joined to $x$ by at least two, but only finitely many, shortest paths. If a region of $\st X$ collapses to a light ray, then at each event the light in one
direction collapses to a single event, and we show that a shortest path to each of these places has to start in this direction, which is impossible. If a region collapses to one event, then after the magnification the past of a distant event in which light from the region meets again contains a half-space. We consider a short light ray in the region,
an event in which light from its beginning meets again, and an event from which light arrives at its end along two routes. The past of the first and the future of the second contain the two half-spaces on the sides of one hyperplane, so together they cover the region (\cref{fig:tworays}). It follows that the sum of the distances from the places of these two events has a
local maximum at each place on the short ray. But unless $X$ is a round sphere, this sum increases in the directions across the ray.

Finite orders of events are the basic objects of causal set theory \cite{BLMS87}, where they
are usually sampled at random. Bombelli \cite{Bombelli00} compared spacetimes of finite volume by
the probabilities with which random events form each finite poset, and conjectured that these
probabilities distinguish them. Braun \cite{Braun25} proved that two suitable spacetimes of the
same finite volume are isometric if, for every $k$, the orders of $k$ independent uniform events
have the same law. The volume of $\st X$ is infinite, but Braun also allows finite measures with a
continuous positive density. In that form his theorem applies to $\st X$ and $\st Y$ when $X$ and
$Y$ have the same dimension, at least two, and gives a conformal isometry. For every such measure, a finite poset has positive probability
exactly when it belongs to $\F(X)$ (\cref{prop:support}). So for the spacetimes $\st X$ it is
enough to know which of the probabilities are zero. This is much less than their values: if the places are uniformly distributed in $X$ and the times are independent normal variables, then the probability that two events are comparable depends on the standard deviation of the times, but the set of orders with positive probability does not.

\begin{corollary}\label{cor:equivalent}
For connected closed Riemannian manifolds $X$ and $Y$ of positive dimension the following
are equivalent.
\begin{enumerate}
\item $X$ and $Y$ are similar.
\item $\F(X)=\F(Y)$.
\item $\st X$ and $\st Y$ are conformally isometric.
\item There are probability measures on $\st X$ and $\st Y$, with continuous positive
densities, for which $k$ independent random events have the same law of causal orders for
every $k\in\N$.
\end{enumerate}
\end{corollary}

\Cref{tab:data} places these results side by side, together with a theorem of Martin and Panangaden \cite{MartinPanangaden06}, by which the order on a countable dense set determines the topology of a globally hyperbolic spacetime. If $\dim X\ge2$, then $\st X$ satisfies the causality assumptions of all of them.

Other results start from related data. M\"uller \cite{Mueller25} shows that a spatially
compact slab of spacetime of volume one is determined by the order of one sequence of events that is distributed according
to volume, and that no fixed number of random events suffices: slabs that are far apart can give nearly the same laws. Lewington
\cite{Lewington26} gives conditions for the laws of a sequence of finite orders to converge to those of a
spacetime of dimension four.

For flat space the finite orders have been studied as orders of
inclusion. A finite poset occurs in $\R\times\R^d$ exactly when it can be represented by balls in $\R^d$, ordered by
inclusion. For every $d$ there are finite posets that need balls of a larger dimension
\cite{BrightwellWinkler89,Meyer93}, and some finite posets are not represented by balls of any dimension
\cite{FFT99,Meyer26}.

There are similar questions about distances. Gromov's curvature sets \cite[Section 3.27]{Gromov07} record the
distance matrices of all $n$-tuples of points, and for all $n$ together they determine a compact metric space up to isometry. For
closed manifolds of the same dimension an inclusion of these sets is enough. A limit of maps that preserve distances
preserves distances, so nothing can collapse. If only comparisons between distances are given, the
scale is lost, as it is here. Le Gouic \cite{LeGouic23} shows that the comparisons between all pairs of distances determine a complete geodesic
space up to scale, and that a compact one can be approximated from the comparisons within finite subsets that
fill it. Arias-Castro \cite{AriasCastro17} treats regions of Euclidean space, and Lassas, Laurikainen and Pankka \cite{LLP26} show that for complete
Riemannian metrics on a given manifold it is enough to compare the distances within triples of points. In these results the comparisons are known to come from points that
fill the space. We know only which orders occur, and not which of them come from sets of events that
fill a region of $\st X$.

\begin{table}[ht]
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{0.27\textwidth}>{\raggedright}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
Given & Class of spacetimes & Recovered\\
\midrule
order on all events & distinguishing, of dimension at least three & conformal structure \cite{HKM76,Malament77}\\
order on a countable dense set & globally hyperbolic & topology \cite{MartinPanangaden06}\\
laws of the orders of $k$ random events, all $k$ & globally hyperbolic, of equal dimension at least three and equal finite weighted volume & conformal structure and the measure
\cite{Braun25}\\
which finite orders occur & $\st X$ with $X$ closed & metric of $X$ up to
scale (\cref{thm:main})\\
\bottomrule
\end{tabular}
\medskip
\caption{What is recovered from the causal order.}
\label{tab:data}
\end{table}

We use throughout that $X$ is closed and that its metric is smooth and does not depend on time.

\Cref{sec:setting} contains the definitions, and \cref{sec:reduction} reduces \cref{thm:main} to \cref{thm:inclusion} and a statement on dimensions, which is proved in \cref{sec:local}. \Cref{sec:allevents,sec:criterion} treat the order on all events and on a countable set of them,
and \cref{sec:wave,sec:collapse,sec:inclusion,sec:constant} contain the proof of \cref{thm:inclusion}, first for variable and then for constant curvature. \Cref{sec:sphere} is about the round sphere. We end with some questions. Appendix~\ref{sec:variation} contains a second proof of the theorem on the order on all events.

\section{Finite orders in a product spacetime}\label{sec:setting}

All manifolds are smooth, and closed manifolds are compact without boundary. Throughout,
$X$ and $Y$ are connected closed Riemannian manifolds of positive dimension, with metrics
$h_X,h_Y$ and distances $d_X,d_Y$. The spacetime $\st X$ carries the metric $-dt^2+h_X$ and
the time orientation of $\partial_t$. Since $X$ is complete, $(s,x)\before(t,y)$ holds
exactly when a future directed timelike curve runs from $(s,x)$ to $(t,y)$. The triangle
inequality shows that $\before$ is a strict partial order. The spacetime is globally
hyperbolic.

Two events $(s,x),(t,y)$ are \emph{spacelike separated} if $|t-s|<d_X(x,y)$. They are
\emph{lightlike related} if they are distinct and $|t-s|=d_X(x,y)$. We write $(s,x)\le(t,y)$ if $t-s\ge d_X(x,y)$. By the triangle inequality, $p\le q\before r$ and $p\before q\le r$ each imply $p\before r$. If $p$ and $q$
are distinct and $p\le q$, then the time of $p$ is less than that of $q$. The \emph{margin} of a relation $(s,x)\before(t,y)$ is the number $t-s-d_X(x,y)>0$. If $a\le a'\before b'\le b$, then the margin of $a\before b$ is at least
that of $a'\before b'$. An event $(t,x)$ is \emph{over} a set $A\subseteq X$ if $x\in A$.

\begin{definition}\label{def:occurs}
A finite poset $(P,<)$ \emph{occurs} in $\st X$ if there is a map $\phi\colon P\to\st X$
such that, for all distinct $p,q\in P$,
\begin{enumerate}
\item if $p<q$, then $\phi(p)\before\phi(q)$, and
\item if $p$ and $q$ are not comparable, then $\phi(p)$ and $\phi(q)$ are spacelike
separated.
\end{enumerate}
We call $\phi$ a \emph{placement} of $P$. The set of isomorphism types of finite posets
that occur in $\st X$ is denoted $\F(X)$.
\end{definition}

A placement is injective, and no two of its events are lightlike related. All conditions
are strict inequalities between continuous functions, so placements of $P$ form an open
subset of $(\st X)^P$. Excluding lightlike pairs costs nothing.

\begin{lemma}\label{lem:strict}
Let $\phi\colon P\to\st X$ be an injective map of a finite poset such that $p<q$ if and
only if $\phi(p)\before\phi(q)$. Then $P$ occurs in $\st X$.
\end{lemma}

\begin{proof}
Write $\phi(p)=(t_p,x_p)$ and put $\phi_\varepsilon(p)=((1-\varepsilon)t_p,x_p)$ for
$0<\varepsilon<1$. If $p<q$, then $t_q-t_p>d_X(x_p,x_q)$, and this persists for small
$\varepsilon$. If $p$ and $q$ are distinct and not comparable, then
$|t_q-t_p|\le d_X(x_p,x_q)$. If the right side is positive, then
$(1-\varepsilon)|t_q-t_p|<d_X(x_p,x_q)$. The distance cannot be zero, since then $\phi(p)=\phi(q)$. As $P$ is finite, one $\varepsilon$ works for all pairs.
\end{proof}

\begin{lemma}\label{lem:conformal}
If $\st X$ and $\st Y$ are conformally isometric, then $\F(X)=\F(Y)$. In particular this
holds if $X$ and $Y$ are similar.
\end{lemma}

\begin{proof}
Let $\Phi\colon\st X\to\st Y$ be a conformal isometry. It maps timelike curves to timelike
curves. The spacetimes are connected, so $\Phi$ either preserves or reverses the time
orientation. In the second case compose it with $(t,y)\mapsto(-t,y)$. Now $\Phi$ and its
inverse preserve $\before$. If $\phi$ is a placement of $P$ in $\st X$, then
$\Phi\circ\phi$ satisfies the hypothesis of \cref{lem:strict}, so $P$ occurs in $\st Y$.
The converse inclusion follows in the same way. If $f\colon X\to Y$ satisfies
$d_Y(f(x),f(x'))=\lambda d_X(x,x')$ and is onto, then $f$ is smooth and multiplies the metric by $\lambda^2$, by the
theorem of Myers and Steenrod \cite{MyersSteenrod39}. So $(t,x)\mapsto(\lambda t,f(x))$ is a conformal isometry.
\end{proof}

\begin{remark}\label{rem:nobound}
There are only finitely many posets with at most $n$ elements. So the members of $\F(X)$
of size at most $n$ take only finitely many values as $X$ varies. In each dimension
$d\ge2$ there are infinitely many flat tori no two of which are similar. Hence for no $n$
do the posets with at most $n$ elements distinguish all closed manifolds.
\end{remark}

\section{Reduction of the main theorem}\label{sec:reduction}

The proof of \cref{thm:main} combines \cref{thm:inclusion} with the following statement.

\begin{proposition}\label{prop:dimension}
If $\F(X)\subseteq\F(Y)$, then $\dim X\le\dim Y$.
\end{proposition}

\begin{proof}[Proof of \cref{thm:main}, assuming
\cref{thm:inclusion,prop:dimension}]
Similar manifolds have the same finite orders by \cref{lem:conformal}. Conversely, let
$\F(X)=\F(Y)$. By \cref{prop:dimension}, applied in both directions, $X$ and $Y$ have the
same dimension $d$. If $d=1$, both are circles, and any two circles are similar. Let
$d\ge2$ and suppose that $X$ and $Y$ are not similar. By \cref{thm:inclusion}, applied in both directions, both are similar to the round sphere $S^d$, and hence to each other. This is a contradiction.
\end{proof}

\Cref{cor:equivalent} also concerns random events. Let $m$ be a Borel probability measure on $\st X$ with a continuous positive density with
respect to the product volume. For the volume of $X$ we may take the Hausdorff measure of dimension $\dim X$ for the distance $d_X$, since it is a constant multiple of the Riemannian volume, and the constant can be absorbed into the density. Let $Z_1,\dots,Z_k$ be independent random events with law
$m$. Almost surely they are distinct, and $\before$ makes them into a poset with $k$
elements.

\begin{proposition}\label{prop:support}
A poset $P$ with $k$ elements belongs to $\F(X)$ if and only if the poset formed by
$Z_1,\dots,Z_k$ is isomorphic to $P$ with positive probability.
\end{proposition}

\begin{proof}
For a fixed event $(s,x)$, the events $(t,y)$ with $|t-s|=d_X(x,y)$ meet each line
$\R\times\{y\}$ in at most two points. They form a null set by Fubini's theorem. So almost
surely no two of the $Z_i$ are equal or lightlike related. Enumerate $P$, and let
$U_P\subseteq(\st X)^k$ be the set of its placements. This set is open, and up to a null
set it is the event that $Z_i\mapsto i$ is an isomorphism onto $P$. If $P\in\F(X)$, then
$U_P$ is nonempty and has positive measure, since $m^{\otimes k}$ charges every nonempty
open set. Conversely, if the random poset is isomorphic to $P$ with positive probability,
then $U_P$ has positive measure for some enumeration, so it is not empty.
\end{proof}

\begin{proof}[Proof of \cref{cor:equivalent}, assuming \cref{thm:main}]
Statements (1) and (2) are equivalent by \cref{thm:main}. The proof of \cref{lem:conformal}
shows that (1) implies (3) and that (3) implies (2). If $X$ and $Y$ are similar, the
homothety of spacetimes in that proof carries any measure as in (4) on $\st X$ to such a
measure on $\st Y$, and preserves the order. So (1) implies (4). Finally, (4) implies (2)
by \cref{prop:support}.
\end{proof}

In (3) it is enough that the conformal isometry and its inverse are continuously differentiable, since the proof of \cref{lem:conformal} uses no more. The one that is constructed there from a similarity is smooth.
For $d\ge2$ the implication from (3) to (1) also follows directly from the proof of \cref{thm:allevents}, without finite orders.

\begin{remark}
The following observation answers the question raised in \cite[Remark 3.9]{Braun25} for the class of spacetimes considered there, whose dimensions are equal and at least three. Braun's data are the laws of the matrices recording which $Z_i\before Z_j$, with the
labels $1,\dots,k$ kept. Bombelli's conjecture concerns the probabilities of the isomorphism types.
For independent events with the same law the two carry the same information. Lewington \cite[Section~1]{Lewington26} notes this
for events drawn from a finite order. Indeed, the law of the matrix is invariant under
permutations of the labels. If $A$ is an order on $\{1,\dots,k\}$ of isomorphism type $P$, then $P$ has $k!/|\mathrm{Aut}(P)|$ labellings, so
\[
  \Pr\bigl((Z_1,\dots,Z_k)\text{ has the order }A\bigr)=\frac{|\mathrm{Aut}(P)|}{k!}\,
  \Pr\bigl((Z_1,\dots,Z_k)\text{ has an order of type }P\bigr).
\]
So if the probabilities of all isomorphism types with $k$ elements agree for two spacetimes, then the labelled laws agree, separately for each $k$, and
Braun's theorems apply.
\end{remark}

\section{Small regions and dimension}\label{sec:local}

This section proves \cref{prop:dimension}. For Minkowski spaces it is known that the dimension can be read off from
the finite posets that occur \cite{BrightwellWinkler89,Meyer93}. This does not give the proposition directly. In a curved $\st Y$ a poset may occur in
arbitrarily small regions although it does not occur in Minkowski space of the same dimension, because
strict relations may become lightlike in the limit. We therefore use a topological argument, which is not affected by this. For given $d$ we construct a finite poset from a triangulated sphere of dimension $d-1$. It occurs in small regions if $\dim X=d$. If it occurred in small regions over a manifold of smaller
dimension, a map from the sphere to the places of the events would contradict the Borsuk--Ulam theorem.

We first show how finite orders tell which posets occur in small regions. A finite poset is \emph{local} in $X$ if there
is an event of $\st X$ such that every neighborhood of it contains a placement of the
poset. Time translations are isometries, so the event can be taken at time zero.

For a finite poset $\sigma$ let $\hat\sigma$ be $\sigma$ with a new least and a new greatest
element. For $k\ge1$ let $\sigma[k]$ consist of $k$ copies of $\hat\sigma$, with every
element of each copy below every element of the next, and one more element $z$ that is not
comparable to any other.

\begin{proposition}\label{prop:local}
A finite poset $\sigma$ is local in $X$ if and only if $\sigma[k]\in\F(X)$ for every $k$.
\end{proposition}

\begin{proof}
Let $\sigma$ be local at $(0,p)$. Choose $q\ne p$, and place $z$ at $(0,q)$. For $r>0$ there
is a placement of $\sigma$ in the set of events $(t,x)$ with $|t|+d_X(p,x)<r$. Adding
$(-2r,p)$ and $(2r,p)$ gives a placement of $\hat\sigma$. Put $k$ copies of it after each
other, translated in time by successive multiples of $5r$. The last event of each copy is at
$p$, and so is the first event of the next, a time $r$ later. So the copies are ordered as
required. All their events have $|t|\le5kr$ and $d_X(p,x)<r$, if the translations are
centered at zero. For small $r$ they are spacelike separated from $(0,q)$.

Conversely, let $\sigma[k]\in\F(X)$ for every $k$, and let $D=\diam X$. In a placement of
$\sigma[k]$ all events other than the image of $z$ are spacelike separated from it, so their
times differ from its time by less than $D$. The $k$ copies of $\hat\sigma$ occupy disjoint
time intervals of total length less than $2D$. One of them has length $\ell<2D/k$. All
events of this copy lie between its first event $(s,x_k)$ and its last, so their distance
from $x_k$ is less than $\ell$. Translate $s$ to zero. A subsequence of the points $x_k$
converges to a point $p$ of the compact space $X$, and every neighborhood of $(0,p)$ contains
a placement of $\sigma$.
\end{proof}

\begin{proof}[Proof of \cref{prop:dimension}]
Let $\F(X)\subseteq\F(Y)$. By \cref{prop:local} every poset that is local in $X$ is local in
$Y$. Put $d=\dim X$ and $e=\dim Y$, and suppose that $e<d$. Then $d\ge2$. We construct a
poset that is local in $X$ and not in $Y$.

Let $S$ be the unit sphere in $\R^d$, with the Euclidean distance of
$\R^d$. Let $0<\delta<2/(d+1)$. Triangulate $S$ by cells of diameter
less than $\delta$, and choose a point $a_A$ in the relative interior of every cell $A$, of
any dimension. Take the events
\[
  c_A=(\delta\dim A,\,a_A)
\]
of $\R\times\R^d$, and let $\sigma$ be the poset that $\before$ induces on them. If $A'$ is a
proper face of $A$, then the times of $c_{A'}$ and $c_A$ differ by at least $\delta>|a_A-a_{A'}|$. Hence
\begin{equation}\label{eq:faces}
  c_{A'}\before c_A .
\end{equation}
Let $u\in S$, let $A$ be a face of a cell that contains $u$, and let $B$ be a face of a cell that contains $-u$. Then
$|a_A-u|<\delta$ and $|a_B+u|<\delta$, so $|a_A-a_B|>2-2\delta>(d-1)\delta$. The times of $c_A$ and $c_B$ differ by at most $(d-1)\delta$. So
\begin{equation}\label{eq:antipodal}
  c_A\text{ and }c_B\text{ are spacelike separated}.
\end{equation}

We first show that $\sigma$ is local in $X$. As in the proof of \cref{lem:strict}, multiplying all times by a
constant slightly less than one gives a placement of $\sigma$ in $\R\times\R^d$. Let $p\in X$
and identify $T_pX$ with $\R^d$. For $u,v$ in a bounded set
$d_X(\exp_p\varepsilon u,\exp_p\varepsilon v)=\varepsilon\,(|u-v|+o(1))$ as
$\varepsilon\to0$. So $(t,u)\mapsto(\varepsilon t,\exp_p\varepsilon u)$ preserves the
finitely many strict inequalities of the placement for small $\varepsilon$.

Now suppose that $\sigma$ is local in $Y$, at $(0,q)$. Let $B_\rho$ be the ball
of radius $\rho$ about $q$. Choose $r$ so small that $B_{4r}$ lies in a coordinate chart and
is strongly convex: any two of its points are joined by a unique minimizing geodesic of $Y$,
which lies in the ball and depends continuously on the points. Let $\phi$ be a placement of $\sigma$ in $(-r,r)\times B_r$.

From $\phi$ we construct a continuous map $G\colon S\to\R\times B_{4r}$. The barycentric subdivision of the triangulation
has one vertex for every cell, and its simplices are the chains $A_0\subset\dots\subset A_k$ of cells. Let $G$
map the vertex of $A$ to $\phi(c_A)$. If $G$ is defined on the simplex of $A_0\subset\dots\subset A_{k-1}$, we map the
segment from a point $v$ of it to the vertex of $A_k$ to the path from $G(v)$ to $\phi(c_{A_k})$ whose time coordinate is affine and
whose spatial part is the minimizing geodesic. The result is continuous and agrees on common faces. If $p\le q$, then every event $w$ on this path from
$p$ to $q$ satisfies $p\le w\le q$. By \eqref{eq:faces} and induction on $k$,
\begin{equation}\label{eq:between}
  \phi(c_{A_0})\le G(u)\le\phi(c_{A_k})
\end{equation}
for every point $u$ of the simplex. In particular $G(u)$ lies over $B_{4r}$. All the cells $A_i$ are faces of $A_k$, and $u\in A_k$.

Let $\pi$ be the projection of $\R\times B_{4r}$ to the chart, a subset of
$\R^e\subseteq\R^{d-1}$. By the Borsuk--Ulam theorem there is $u\in S$ with
$\pi G(u)=\pi G(-u)$. The events $G(u)$ and $G(-u)$ are at the same place, and we may assume that
$G(u)\le G(-u)$, since otherwise we exchange $u$ and $-u$. By \eqref{eq:between} there are cells $A$ and $B$ with
\[
  \phi(c_A)\le G(u)\le G(-u)\le\phi(c_B),
\]
where $A$ is a face of a cell that contains $u$, and $B$ is a cell that contains $-u$. This contradicts \eqref{eq:antipodal}, since $\phi$ is a placement.
\end{proof}

\section{The order on all events}\label{sec:allevents}

The order on all events at once determines $X$ up to scale. This follows from the theorem of
Hawking, King, McCarthy and Malament and an analysis of conformal Killing fields, whose ingredients are known. Apostolopoulos and Tsamparlis
\cite[Theorem 2.1]{ApostolopoulosTsamparlis99} determined the conformal Killing fields of a product $\st N$ from
those of $N$. When the space is three-dimensional, Sonego \cite{Sonego10} derived equation \eqref{eq:hess} below and studied locally which
products are conformal to each other. S\'anchez and Senovilla \cite{SanchezSenovilla07} proved that a
static spacetime with compact space splits as a product in only one way, for a fixed metric. We have not found the
statement for closed manifolds and conformal maps in the literature, so we give the proof. Appendix~\ref{sec:variation} contains another one, which
uses none of these results and does not treat the round sphere separately.

\begin{lemma}\label{lem:flat}
Let $N$ be a connected Riemannian manifold of dimension $d\ge2$. If $\st N$ is locally
conformally flat, then $N$ has constant sectional curvature.
\end{lemma}

\begin{proof}
Write $h$ for the metric of $N$, $S$ for its scalar curvature, and $g=-dt^2+h$. Curvature
components of $g$ with an index $t$ vanish, and $S$ is also the scalar curvature of $g$. The
Schouten tensor of $g$ is
\[
  P=\frac1{d-1}\Bigl(\operatorname{Ric}_h-\frac{S}{2d}\,g\Bigr),
  \qquad P(\partial_t,\partial_t)=\frac{S}{2d(d-1)} .
\]
Let $d\ge3$. The Weyl tensor vanishes, so the curvature tensor is the Kulkarni--Nomizu
product of $P$ and $g$. Its components with two indices $t$ give
$P(\partial_t,\partial_t)\,h=P|_{TN}$, that is, $\operatorname{Ric}_h=(S/d)\,h$. Then
$P|_{TN}=\frac{S}{2d(d-1)}h$, and the spatial components say that all sectional curvatures at
a point are $\frac{S}{d(d-1)}$. By Schur's lemma this is constant.

Let $d=2$, and let $\kappa=S/2$ be the Gaussian curvature. The Cotton tensor of $g$ vanishes.
Its component $\nabla_iP_{tt}-\nabla_tP_{it}=\partial_i\kappa/2$ is therefore zero.
\end{proof}

\begin{theorem}\label{thm:allevents}
Let $X$ and $Y$ be connected closed Riemannian manifolds of the same dimension $d\ge2$. If
there is a bijection $\Phi\colon\st X\to\st Y$ such that $p\before q$ if and only if
$\Phi(p)\before\Phi(q)$, then $X$ and $Y$ are similar.
\end{theorem}

\begin{proof}
The spacetimes are globally hyperbolic and have dimension at least three. By
\cite{HKM76,Malament77} $\Phi$ is a smooth conformal isometry. It preserves the time
orientation. Let $g=-dt^2+h$ be the metric of $\st X$, with $h=h_X$, and let $t'$ be the time
of $\st Y$. The pullback of $-dt'^2+h_Y$ is $g'=\Omega^2g$ for a positive function $\Omega$.
Let $K=a\,\partial_t+b$, with $b$ tangent to $X$, be the pullback of $\partial_{t'}$. It is
a Killing field of $g'$, hence a conformal Killing field of $g$. It is timelike and future
directed, so $a>|b|$. The equation $L_Kg=2\psi g$ has the components
\[
  \psi=\partial_ta,\qquad \partial_tb=\nabla a,\qquad L_bh=2(\partial_ta)\,h .
\]
Differentiate the last one in $t$ and use the second:
\begin{equation}\label{eq:hess}
  \operatorname{Hess}a=(\partial_t^2a)\,h .
\end{equation}
Taking the trace gives $\partial_t^2a=\frac1d\Delta a$, where $\Delta$ is the trace of the
Hessian. Expand $a(t,\cdot)$ in eigenfunctions of $\Delta$. The component with eigenvalue
$-\mu$ is $\cos(\omega t)\,u+\sin(\omega t)\,v$ with $\omega^2=\mu/d$ if $\mu>0$, and
$\alpha+\beta t$ with constants $\alpha,\beta$ if $\mu=0$. The expansion converges with all
spatial derivatives. The component with $\mu=0$ is the mean of $a(t,\cdot)$ over $X$. It is positive for all $t\in\R$, so $\beta=0$ and
$\alpha>0$. The Sobolev norms of $a-\alpha$ are controlled by conserved quantities of the wave equation, so they are bounded uniformly in $t$. Multiplying
\eqref{eq:hess} by $\cos(\omega t)$ or $\sin(\omega t)$ and averaging over long times, we find that it holds for every frequency separately.

\emph{Some $\mu>0$ contributes.} Then there is a nonconstant function $u$ on $X$ with
$\operatorname{Hess}u=-\omega^2u\,h$. By Obata's theorem \cite{Obata62} $X$ is a round
sphere. So $\st X$ is locally conformally flat, hence so is $\st Y$, and $Y$ has constant
sectional curvature by \cref{lem:flat}. Since $\st Y$ is simply connected, $Y$ is a closed
simply connected manifold of constant curvature. It is a round sphere too.

\emph{Otherwise} $a=\alpha$ is constant.
Then $\partial_tb=0$ and $L_bh=0$, so $b$ is a Killing field of $X$ that does not depend on
time. From $g'(K,K)=-1$ we get $\Omega^2=(\alpha^2-|b|^2)^{-1}$. Since
$K$ is the pullback of $\partial_{t'}$, the function $\tau=t'\circ\Phi$ satisfies
$d\tau=-g'(K,\cdot)$. Hence
\[
  d\tau(b)=-\Omega^2|b|^2=-\frac{|b|^2}{\alpha^2-|b|^2}\le0 .
\]
At a fixed time the left side is the derivative of a function on $X$ along $b$. Its integral
over $X$ is zero, because $b$ is divergence free.  So $b=0$, $K=\alpha\,\partial_t$ and
$\Omega=1/\alpha$. Now $d\tau=\alpha^{-1}dt$, and $\Phi$ maps each line $\R\times\{x\}$ to a
line $\R\times\{f(x)\}$. Comparing the spatial parts of $g'$ and $\Omega^2 g$ gives
$f^*h_Y=\alpha^{-2}h_X$. So $X$ and $Y$ are similar.
\end{proof}

\begin{remark}\label{rem:essential}
Let $Y=X$, and suppose that $X$ is not similar to the round sphere. Then the second case applies, and $\alpha=1$ because $f$ maps $X$
onto itself. So every conformal diffeomorphism of $\st X$ that preserves the time orientation is an isometry.
Garc\'\i a-Heveling and Zeghib \cite[Conjecture 1.3]{GHZ25} conjecture that, among the causal spacetimes without observer horizons,
only $\st{S^d}$ has a conformal group that is not the isometry group of any conformal metric. The proof above
confirms this for the products $\st X$ with $X$ closed and of dimension at least two.
\end{remark}

\section{Placing a countable set of events}\label{sec:criterion}

\Cref{thm:inclusion} rests on a criterion that compares placements of all finite sets of events
with a placement of one countable set. Let $X$ and $Y$ have the same dimension $d\ge2$. Rescaling changes neither $\F(X)$ nor $\F(Y)$, so we may assume that both have diameter one. Then they are similar exactly when they are isometric.

Choose a countable dense set $E$ of events of $\st X$, and in it pairs $a_i\before b_i$,
$i\in\N$, such that every nonempty open subset of $\st X$ contains the whole diamond
between $a_i$ and $b_i$ for some $i$. We say that a map from a subset of $E$ to $\st Y$
\emph{preserves strict comparisons} if it takes pairs related by $\before$ to pairs related
by $\before$ in the same direction, and spacelike separated pairs to spacelike separated
pairs. Nothing is required of lightlike related pairs. Such a map takes distinct events to distinct events unless they are lightlike related.

\begin{theorem}\label{thm:criterion}
Let $X$ and $Y$ have the same dimension $d\ge2$ and diameter one, and let $E$ and the pairs $(a_i,b_i)$ be as above. The following are equivalent.
\begin{enumerate}
\item $X$ and $Y$ are isometric.
\item There is a map $E\to\st Y$ that preserves strict comparisons.
\item There are numbers $c_i>0$ such that every finite subset of $E$ has a map to $\st Y$
that preserves strict comparisons and gives the pair $(a_i,b_i)$ margin at least $c_i$
whenever both of its events belong to the subset.
\end{enumerate}
\end{theorem}

In (3) the numbers $c_i$ are fixed before the finite subset is chosen, and they may tend
to zero at any rate. If $\F(X)\subseteq\F(Y)$, then every finite subset of $E$, with the
order $\before$, occurs in $\st X$ by \cref{lem:strict} and hence in $\st Y$. So it has a map
to $\st Y$ that preserves strict comparisons, but its positive margins depend on the subset. The proof of \cref{thm:inclusion} consists in finding $c_i$ when
$X$ is not similar to a round sphere.

That $\before$ on a countable dense set determines the topology of a globally hyperbolic spacetime is
known \cite{MartinPanangaden06}. Braun \cite[Theorem 3.3]{Braun25} extends a map that preserves $\before$ from a
dense set to a chronological isomorphism, if its image is dense. Bleybel \cite[Lemma 3.5]{Bleybel24} proves this for
bijections between countable dense sets without lightlike related pairs. In (2) the image of $E$ is not assumed to be dense in $\st Y$.
That nothing is missing from the target has to be proved, and the proof uses that $X$ is
closed.

We begin the proof of \cref{thm:criterion}. If $f\colon X\to Y$ is an isometry, then $(t,x)\mapsto(t,f(x))$ satisfies (2). Given a map as
in (2), let $c_i$ be the margin that it gives to $(a_i,b_i)$. Its restrictions show (3). It
remains to prove that (3) implies (1).

Enumerate $E=\{e_1,e_2,\dots\}$, and let $\phi_n\colon\{e_1,\dots,e_n\}\to\st Y$ be a map as
in (3), translated in time so that $\phi_n(e_1)$ has time zero.

\begin{lemma}\label{lem:chains}
Every $e\in E$ is joined to $e_1$ by a finite chain in $E$ in which successive events are
spacelike separated.
\end{lemma}

\begin{proof}
Let $S(w)$ be the set of events spacelike separated from $w$. It is open, and $w$ lies in its
closure. Let $U$ be the union of the sets $S(w)$ over all $w\in E$ that are joined to $e_1$ by
such a chain. It is open and not empty. Let $p$ be in its closure. Choose $u$ with $p\in
S(u)$. All events near $p$ are spacelike separated from all events near $u$. Choose
$w'\in U\cap E$ near $p$ and then $u'\in E$ near $u$. The event $w'$ is joined to $e_1$, hence
so is $u'$, and $p\in S(u')\subseteq U$. So $U$ is also closed, and $U=\st X$ by connectedness.
Every member of $E\cap U$ is joined to $e_1$.
\end{proof}

Since $Y$ has diameter one, the times of spacelike separated events of $\st Y$ differ by less
than one. By \cref{lem:chains} the times of $\phi_n(e)$ are bounded for each fixed $e\in E$.
After passing to a diagonal subsequence, $\phi_n(e)$ converges to an event $f(e)$ for every
$e\in E$. In the limit
\begin{equation}\label{eq:weak}
  p\before q\Rightarrow f(p)\le f(q),\qquad
  p,q\text{ spacelike separated}\Rightarrow f(p)\not\before f(q)
  \qquad(p,q\in E),
\end{equation}
and $f(a_i)\before f(b_i)$ for every $i$, since the margin is at least $c_i$.

Let $p\before q$ be any events of $\st X$. The set of events strictly between them is open and
not empty, so it contains some $a_i$ and $b_i$. For $p,q\in E$ this gives
$f(p)\le f(a_i)\before f(b_i)\le f(q)$, and therefore
\begin{equation}\label{eq:strict}
  p\before q\Rightarrow f(p)\before f(q)\qquad(p,q\in E).
\end{equation}

Thus $f$ satisfies the hypothesis of the following proposition, with $O=\st X$ and
$M=\st Y$. We state it for a more general target, since in \cref{sec:collapse} the target is a plane wave.

Let $M$ be a topological manifold with two relations $\before$ and $\le$ that have the following properties. They are the properties of the causal order that the proof uses. In \ref{M:corner} one may think of $R(A,B)$ as the continuation beyond $B$ of a light ray from
$A$ to $B$: a causal curve that leaves this ray at $B$ has a corner there, and can be replaced by a timelike curve.
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item\label{M:order} The relation $\before$ is open. The relation $\le$ is a closed partial
order. If $A\before B$, then $A\le B$ and $A\ne B$. If $A\le B\before C$ or $A\before B\le C$,
then $A\before C$.
\item\label{M:corner} For all $A\le B$ with $A\ne B$ there is a set $R(A,B)$, any two members of
which are comparable under $\le$, such that $B\le C$ and $A\not\before C$ imply $C\in R(A,B)$.
\item\label{M:time} On every compact subset of $M$ there is a continuous function $\theta$ with
$\theta(A)<\theta(B)$ whenever $A\le B$ and $A\ne B$.
\item\label{M:compact} The sets $\{C:A\le C\le B\}$ are compact.
\end{enumerate}
We call $A,B\in M$ \emph{spacelike separated} if neither $A\le B$ nor $B\le A$.

These properties hold for $\st Y$. The time coordinate serves as $\theta$. For
\ref{M:corner} let $a\le b\le c$, $a\ne b$ and $a\not\before c$. The time from $a$ to $c$
is the distance of their places, so the same holds from $a$ to $b$ and from $b$ to $c$. Fix a
minimizing geodesic $\gamma$ of $Y$ from the place of $a$ to that of $b$. It has positive
length. Following it by a minimizing geodesic to the place of $c$ gives a curve whose length is
the distance between its ends. This curve is a geodesic, so it has no corner. Hence $c$ lies on
the curve $R(a,b)=\{(t_b+s,\tilde\gamma(s)):s\ge0\}$, where $t_b$ is the time of $b$ and
$\tilde\gamma$ is the unit speed geodesic that continues $\gamma$ beyond the place of $b$. Any
two events of this curve are comparable under $\le$.

\begin{proposition}\label{prop:extension}
Let $O\subseteq\st X$ be open, let $E$ be a countable dense set of events, and let $M$ satisfy
\ref{M:order}--\ref{M:compact}. Let $f\colon E\cap O\to M$ be a map such that
for $p,q\in E\cap O$
\begin{enumerate}
\item $p\before q$ implies $f(p)\before f(q)$, and
\item if $p,q$ are spacelike separated, then $f(p)\not\before f(q)$.
\end{enumerate}
Then $f$ extends to a continuous injective map $F\colon O\to M$ such that $p\before q$ if and only
if $F(p)\before F(q)$, for all $p,q\in O$. It maps spacelike separated events to spacelike
separated ones.
\end{proposition}

In the proof all events considered are in $O$, and those of $E$ are chosen close to the
events that they approximate. We first define two limits of $f$ at every event, one from the past
and one from the future, and then show that they agree.

For an event $p$ choose $w_1\before w_2\before\cdots$ in $E$ converging to $p$ with
$w_n\before p$, and $q\in E$ with $p\before q$. The images $f(w_n)$ increase and lie between
$f(w_1)$ and $f(q)$, in a compact set. If $A$ and $B$ are limits of two subsequences, then
$A\le B\le A$, since $\le$ is closed. So $f(w_n)$ converges. Let $F^-(p)$ be the limit. If
$v_n\before p$ is any other sequence in $E$ converging to $p$, then for each $m$ we have
$w_m\before v_n\before w_{m'}$ for all large $n$ and suitable $m'$ depending on $n$. Hence
$f(w_m)\le f(v_n)\le F^-(p)$, and $f(v_n)\to F^-(p)$, again because $\le$ is closed. Define
$F^+(p)$ in the same way with events of $E$ after $p$.

\begin{lemma}\label{lem:envelopes}
Let $p\ne q$ be events of $O$, and let $\pm$ denote a choice of one of the two limits.
\begin{enumerate}
\item $F^-(p)\le F^+(p)$, and $F^-(p)\le f(p)\le F^+(p)$ if $p\in E$.
\item If $p\before q$, then $F^+(p)\before F^-(q)$.
\item If $p$ and $q$ are spacelike separated, then so are $F^\pm(p)$ and $F^\pm(q)$, for all
four choices of signs.
\item If $p$ and $q$ are lightlike related and $p\le q$, then $F^\pm(p)\le F^\pm(q)$ and
$F^\pm(p)\not\before F^\pm(q)$, with the same sign on both sides.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is clear from the first hypothesis on $f$. For (2) choose $e,e'\in E$ with $p\before
e\before e'\before q$, with $e$ close to $p$ and $e'$ close to $q$. Then
$F^+(p)\le f(e)\before f(e')\le F^-(q)$.

(3) Let $P$ and $Q$ be the chosen images of $p$ and $q$, and suppose that $P\le Q$. Let $p'$ be
at the place of $p$, a little earlier, and still spacelike separated from $q$. By (2) and (1),
$F^+(p')\before F^-(p)\le P\le Q$, so $F^+(p')\before Q$. Now $F^+(p')$ and $Q$ are limits of
$f(e_n')$ and $f(e_n'')$ for events of $E$ converging to $p'$ and $q$. The relation $\before$
is open, so $f(e_n')\before f(e_n'')$ for large $n$. But $e_n'$ and $e_n''$ are then spacelike
separated, contrary to the second hypothesis on $f$. In the same way $Q\le P$ is impossible.

(4) Let $p=(s,x)$ and $q=(t,y)$ with $t-s=d_X(x,y)>0$, and take the sign $-$. For small
$\varepsilon>0$ the event $(s-2\varepsilon,x)$ is strictly before $(t-\varepsilon,y)$. Approximate
both by events of $E$ and let $\varepsilon\to0$. This gives $F^-(p)\le F^-(q)$. The events
$(s-\varepsilon,x)$ and $(t-2\varepsilon,y)$ are spacelike separated. If
$F^-(p)\before F^-(q)$ held, then approximating them by events of $E$ would contradict
the second hypothesis on $f$. The sign $+$ is similar.
\end{proof}

Call $p$ a \emph{jump} if $F^-(p)\ne F^+(p)$. For an event $p=(t,x)$ of $O$ let $\rho>0$ be less
than half the injectivity radius of $X$ and so small that all events $(t+r,\exp_xru)$ with
$0\le r<\rho$ and $|u|=1$ lie in $O$.

\begin{lemma}\label{lem:conejumps}
Let $p=(t,x)$ be a jump. There is at most one unit vector $u\in T_xX$ for which some event
$(t+r,\exp_xru)$ with $0<r<\rho$ is not a jump.
\end{lemma}

\begin{proof}
Put $a=F^-(p)$ and $b=F^+(p)$, so that $a\le b$ and $a\ne b$. Let $q$ be an event as in the
statement that is not a jump, and let $c$ be the common value of $F^\pm(q)$. By
\cref{lem:envelopes}\,(4) $b\le c$ and $a\not\before c$. So $c\in R(a,b)$ by \ref{M:corner}.

Suppose that there are two such events $q=(t+r,\exp_xru)$ and $q'=(t+r',\exp_xr'u')$ with
$u\ne u'$. Minimizing geodesics of length less than $\rho$ from $x$ are unique, so
$d_X(\exp_xru,\exp_xr'u')>|r-r'|$. Thus $q$ and $q'$ are spacelike separated, and by
\cref{lem:envelopes}\,(3) so are their images. But both images lie in $R(a,b)$, whose members are comparable.
\end{proof}

\begin{lemma}\label{lem:nojumps}
There are no jumps.
\end{lemma}

\begin{proof}
On a compact interval of a line $\R\times\{x\}$ inside $O$ the limits $F^\pm$ stay between the images of two events of $E$, in a compact set by \ref{M:compact}. Let $\theta$ be as in \ref{M:time} on this
set. At a jump $\theta(F^+)>\theta(F^-)$. By
\cref{lem:envelopes}\,(2) the open intervals between these numbers, for the jumps on one such interval, are disjoint. So every line contains only countably many jumps.

Let $p=(t,x)$ be a jump. By \cref{lem:conejumps} there is a unit vector $u\in T_xX$ such that all events
$q_r=(t+r,y_r)$ with $y_r=\exp_xru$ and $0<r<\rho$ are jumps. Since $d\ge2$, there are two places $z,z'$ close to
$x$ whose directions from $x$ differ from each other and from $\pm u$. For small $r$ the directions from $y_r$ to $z$
and to $z'$ are then also different. The number $\rho$ can be chosen uniformly near $p$. So \cref{lem:conejumps}, applied
to $q_r$, shows that one of the events
\[
  \bigl(t+r+d_X(y_r,z),z\bigr),\qquad \bigl(t+r+d_X(y_r,z'),z'\bigr)
\]
is a jump. If $r<r'$, then $d_X(y_r,z)<r'-r+d_X(y_{r'},z)$, because $z$ is not on the geodesic through $y_r$ and
$y_{r'}$. So the first time is strictly increasing in $r$, and so is the second. As $r$ ranges over an interval, we
find uncountably many jumps over $z$ or over $z'$, a contradiction.
\end{proof}

\begin{proof}[End of the proof of \cref{prop:extension}]
Let $F(p)$ be the common value of $F^\pm(p)$. It equals $f(p)$ for $p\in E$.

\emph{$F$ is continuous.} Let $w,v\in E$ with $w\before p\before v$. If $p'$ is close to
$p$, then $w\before p'\before v$, so $f(w)\le F(p')\le f(v)$. As $w$ and $v$ tend to $p$, both
bounds tend to $F(p)$. Since $\le$ is closed and the sets in \ref{M:compact} are compact,
$F(p')\to F(p)$ as $p'\to p$.

\emph{$F$ preserves and reflects $\before$, and is injective.} By \cref{lem:envelopes} $F$
preserves $\before$ and spacelike separation, and it maps lightlike related events to events
that are not related by $\before$. This gives $p\before q$ if and only if $F(p)\before F(q)$.
Suppose that $F(p)=F(q)$ with $p\ne q$. Then $p$ and $q$ are lightlike related. Let $p'$ be at
the place of $p$, slightly later if $p\le q$ and slightly earlier if $q\le p$. Then $p'$ is
strictly related to $p$ and spacelike separated from $q$. So $F(p')$ is strictly related to
$F(p)$ and spacelike separated from $F(q)=F(p)$, a contradiction.
\end{proof}

We return to the limit $f$ on all of $E$. Let $F\colon\st X\to\st Y$ be the extension given by
\cref{prop:extension}. For $t\in\R$ let $\psi_t\colon X\to Y$ be the spatial part of
$F(t,\cdot)$. Distinct events at time $t$ are spacelike separated, and so are their images.
Hence $\psi_t$ is injective. It is continuous, and $X$ and $Y$ are closed connected manifolds of
the same dimension. By invariance of domain $\psi_t$ is a homeomorphism onto $Y$. The map
$(t,x)\mapsto(t,\psi_t(x))$ is a continuous bijection of $\st X$ onto $\st Y$. It is a
homeomorphism on $[-T,T]\times X$ for every $T$, by compactness. So for fixed $y\in Y$ the time
$g_t(y)$ of $F(t,\psi_t^{-1}(y))$ depends continuously on $t$. We show that it tends to
$\pm\infty$ as $t\to\pm\infty$. Then $g_t(y)$ takes every real value, and $F$ is onto.

Fix $x_0\in X$, and let $\theta(t)$ be the time of $F(t,x_0)$. This function is increasing.
Since $X$ has diameter one,
\[
  F(t-2,x_0)\before F(t,x)\before F(t+2,x_0)\qquad(x\in X).
\]
Suppose that $\theta$ is bounded above. Then $\theta(t+2)-\theta(t-2)\to0$ as $t\to\infty$. By
the display, $\psi_t(X)$ lies in a ball about the place of $F(t-2,x_0)$ whose radius is this
difference. For large $t$ this contradicts $\psi_t(X)=Y$, since $Y$ has diameter one. So
$\theta(t)\to\infty$, and $g_t(y)\ge\theta(t-2)\to\infty$. The case $t\to-\infty$ is the same.

\begin{proof}[End of the proof of \cref{thm:criterion}]
Assume (3). The map $F$ is a bijection that preserves and reflects $\before$. By
\cref{thm:allevents} $X$ and $Y$ are similar. They have the same diameter, so they are
isometric.
\end{proof}

\section{The geometry near a light ray}\label{sec:wave}

If the margin of a relation tends to zero, its two images become almost lightlike related. In \cref{sec:collapse} we enclose the images of a region of $\st X$ between two such events $p_n\before q_n$ of $\st Y$ and magnify. This section describes the limit. By \cref{lem:waveorder}
the order converges to that of a plane wave. \Cref{lem:cones} concerns the past of an event that may leave the magnified region: its limit is empty, or everything, or the past of a point, or it is bounded by a null hypersurface.

Let $d=\dim Y\ge2$. The letter $C$ denotes constants that
depend only on $Y$, and $\beta>0$ is a number that depends only on $Y$. It is assumed to be
as small as necessary finitely many times.

Let $p_n\before q_n$ be events of $\st Y$. Let $T_n\le\beta/25$ be the time from $p_n$ to $q_n$,
let $\delta_n<T_n$ be the distance of their places, and put
\[
  \mu_n=T_n-\delta_n,\qquad \nu_n=T_n+\delta_n,\qquad a_n=\sqrt{\mu_n\nu_n}.
\]
We assume that $a_n\to0$. Since $\mu_n\le\nu_n$, also $\mu_n\to0$. Let $\gamma_n$ be the unit
speed geodesic of $Y$ that starts at the place of $p_n$ and passes through the place of $q_n$ at
parameter $\delta_n$. If the places coincide, any direction will do. Let $e_1,\dots,e_{d-1}$ be
parallel orthonormal fields along $\gamma_n$ that are orthogonal to it. The coordinates
\[
  (s,z)\mapsto\exp_{\gamma_n(s)}\Bigl(\sum z^ie_i(s)\Bigr),\qquad |s|,|z|<\beta,
\]
form a chart, in which $d_Y^2$ is smooth. The metric is
\begin{equation}\label{eq:fermi}
  \bigl(1-\kappa_s(z,z)+O(|z|^3)\bigr)ds^2+O(|z|^2)\,ds\,dz+\bigl(1+O(|z|^2)\bigr)dz^2,
\end{equation}
where $\kappa_s(z,z)$ is the curvature term $\langle R(z,\dot\gamma_n)\dot\gamma_n,z\rangle$ at
$\gamma_n(s)$. By compactness all derivatives are bounded independently of $n$. After passing to a
subsequence the metrics and the functions $d_Y^2$ converge in these charts with all derivatives,
and $\nu_n\to\nu\ge0$.

On the axis $z=0$ the distance is $|s-s'|$, and by the first variation formula the derivative of
$d_Y^2$ in $z$ and $z'$ vanishes there. So Taylor's formula gives
\begin{equation}\label{eq:M}
  d_Y^2\bigl((s,z),(s',z')\bigr)=(s-s')^2+M_n(s,s',z,z')[z,z'],
\end{equation}
where $M_n$ is a quadratic form in $(z,z')$ whose coefficients depend smoothly on the four
arguments and converge with all derivatives. If $s=s'$ and $z=z'=0$, then the form is
$|z-z'|^2$. Hence
\begin{equation}\label{eq:Mbound}
  \bigl|M_n(s,s',z,z')[w,w']-|w-w'|^2\bigr|\le C\beta(|w|^2+|w'|^2).
\end{equation}

Let $t$ be the time counted from $p_n$. We introduce coordinates $(u,v,\zeta)$ by
\[
  t=\tfrac12(\mu_nu+\nu_nv),\qquad s=\tfrac12(\nu_nv-\mu_nu),\qquad z=a_n\zeta,
\]
so that $p_n=(0,0,0)$ and $q_n=(1,1,0)$. For events $P=(u,v,\zeta)$ and $P'=(u',v',\zeta')$ let
$S_n(P,P')$ be the square of their time difference minus the square of the distance of their
places, divided by $a_n^2$. By \eqref{eq:M}
\begin{equation}\label{eq:Sn}
  S_n(P,P')=(u'-u)(v'-v)-M_n(s,s',a_n\zeta,a_n\zeta')[\zeta,\zeta'].
\end{equation}
Let $W$ be the set of $(u,v,\zeta)\in\R\times\R\times\R^{d-1}$ with $|\nu v|<\beta$. A compact
subset of $W$ lies in the chart for large $n$, and there $s\to\nu v/2$. So $S_n$ converges to
\[
  S(P,P')=(u'-u)(v'-v)-m_{v,v'}[\zeta,\zeta'],\qquad
  m_{v,v'}=\lim M_n\bigl(\tfrac{\nu v}2,\tfrac{\nu v'}2,0,0\bigr),
\]
with all derivatives, uniformly on compact sets. By \eqref{eq:fermi} the metrics
$a_n^{-2}(-dt^2+h_Y)$ converge in the same sense to the plane wave
\[
  \hat g=-du\,dv+|d\zeta|^2-\tfrac{\nu^2}4\kappa_{\nu v/2}(\zeta,\zeta)\,dv^2 .
\]
If $\nu=0$, this is the Minkowski metric. We orient $W$ so that $v$ increases, or $u$ increases if
$v$ is constant, along future directed causal curves.

For $v<v'$ let $c_{v,v'}(\zeta,\zeta')$ be the minimum of
\[
  I(z)=\int_v^{v'}\Bigl(|\dot z|^2-\tfrac{\nu^2}4\kappa_{\nu w/2}(z,z)\Bigr)dw
\]
over all curves $z$ in $\R^{d-1}$ from $z(v)=\zeta$ to $z(v')=\zeta'$. If $\nu=0$, the second term vanishes and the
minimizer is a straight segment. If $\nu>0$, the interval has length at
most $2\beta/\nu$. For small $\beta$, Poincar\'e's inequality makes the second term smaller than a
quarter of the first on curves that vanish at the ends. So there is a unique minimizer, it is the
only critical point, and it satisfies $|z|\le C(|\zeta|+|\zeta'|)$. In particular
\begin{equation}\label{eq:cbound}
  c_{v,v'}(\zeta,\zeta')\ge\frac{|\zeta-\zeta'|^2}{v'-v}-C(v'-v)\bigl(|\zeta|^2+|\zeta'|^2\bigr).
\end{equation}
For $P,P'\in W$ write $P\before P'$ if $v<v'$ and $u'-u>c_{v,v'}(\zeta,\zeta')$. Write $P\le P'$ if
$v<v'$ and $u'-u\ge c_{v,v'}(\zeta,\zeta')$, or if $v=v'$, $\zeta=\zeta'$ and $u\le u'$. A curve
parametrized by $v$ is timelike for $\hat g$ exactly when $\dot u$ exceeds the integrand of $I$, and
$v$ strictly increases along every future directed timelike curve. So $\before$ is the
chronological order of $(W,\hat g)$.

\begin{lemma}\label{lem:waveorder}
\begin{enumerate}
\item If $v<v'$, then $(v'-v)\,c_{v,v'}(\zeta,\zeta')=m_{v,v'}[\zeta,\zeta']$. In particular,
if $v<v'$, then $P\before P'$ if and only if $S(P,P')>0$.
\item $W$ with $\before$ and $\le$ has the properties \ref{M:order}--\ref{M:compact}. If
$P\le Q\le R$ and $P\not\before R$, then $P,Q,R$ lie on one null geodesic of $\hat g$. If
$P\ne R$, this geodesic is determined by $P$ and $R$, and if $P\ne Q$, by $P$ and $Q$. Any two
points of a null geodesic are related by $\le$ and not by $\before$.
\item Let $P_n\to P$ and $P_n'\to P'$ in $W$. If $P\before P'$, then $P_n\before P_n'$ in $\st Y$ for
all large $n$. If $P_n\le P_n'$ in $\st Y$ for infinitely many $n$, then $P\le P'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $u'-u>c_{v,v'}(\zeta,\zeta')$. Then $P$ and $P'$ are joined by a compact curve that is
timelike for $\hat g$, hence for $-dt^2+h_Y$ when $n$ is large. So $S_n(P,P')>0$ and
$S(P,P')\ge0$. This shows $m_{v,v'}[\zeta,\zeta']\le(v'-v)c_{v,v'}(\zeta,\zeta')$.

For the converse, let $\lambda\mapsto(s_n(\lambda),a_n\zeta_n(\lambda))$, $0\le\lambda\le1$, be the
minimizing geodesic of $Y$ between the places with coordinates $(s,a_n\zeta)$ and
$(s',a_n\zeta')$. It depends smoothly on its ends, and it lies on the axis if they do. So
$\zeta_n$ and its derivatives are bounded, and after passing to a subsequence $\zeta_n\to z$ in
$C^1$, while $s_n$ converges in $C^1$ to the affine function from $\nu v/2$ to $\nu v'/2$. By
\eqref{eq:fermi}
\[
  d_Y^2=\int_0^1\Bigl(\dot s_n^2+a_n^2|\dot\zeta_n|^2
   -a_n^2\kappa_{s_n}(\zeta_n,\zeta_n)\dot s_n^2\Bigr)d\lambda+O(a_n^3),
  \qquad\int_0^1\dot s_n^2\,d\lambda\ge(s'-s)^2 .
\]
Subtract $(s'-s)^2$, divide by $a_n^2$ and let $n\to\infty$. With $w=v+\lambda(v'-v)$ this gives
$m_{v,v'}[\zeta,\zeta']\ge(v'-v)I(z)\ge(v'-v)c_{v,v'}(\zeta,\zeta')$.

(2) If $v<v'<v''$, then $c_{v,v''}(\zeta,\zeta'')$ is the minimum over $\zeta'$ of
$c_{v,v'}(\zeta,\zeta')+c_{v',v''}(\zeta',\zeta'')$, and it is attained only at the point of the
minimizer over $v'$. This gives transitivity and the mixed rules in \ref{M:order}. The relation
$\before$ is open because $S$ is continuous, and $\le$ is closed by \eqref{eq:cbound}. The null
geodesics of $\hat g$ are the lines on which $v$ and $\zeta$ are constant, and the curves
$v\mapsto(u(v),v,z(v))$ for which $z$ is a critical point of $I$ and $\dot u$ equals the
integrand. Every critical curve is the unique minimizer between any two of its points. This gives
the last statement of (2). Let $P\le Q\le R$, $P\not\before R$ and $P\ne R$. If $P$ and $R$ have the same
$v$, all three points are on one line of the first kind. Otherwise $u_R-u_P=c$, equality holds
throughout, and $Q$ lies on the null geodesic of the second kind through $P$ and $R$. Two
distinct points related by $\le$ but not by $\before$ determine the null geodesic through them, so
it is also determined by $P$ and $Q$ if $P\ne Q$. This proves \ref{M:corner}. For \ref{M:time} let
$K$ be compact. On $K$ we have $c_{v,v'}\ge-\Lambda(v'-v)$ for some $\Lambda$ by
\eqref{eq:cbound}, so $\theta=u+(\Lambda+1)v$ is strictly increasing. For \ref{M:compact} let
$A\le P\le B$. The minimizers from $A$ to $P$ and from $P$ to $B$ form a curve $z$ with
$I(z)\le u_B-u_A$ over a fixed interval. By Poincar\'e's inequality this bounds
$\int|\dot z|^2$, hence $\zeta_P$, and then $u_P$.

(3) We begin with the second statement. In this part the constants $C$ may also depend on a bound for
the coordinates of $P_n$ and $P_n'$. Let $P_n\le P_n'$ in $\st Y$ and write $\Delta u,\Delta v,\Delta s,\Delta t$ for the
differences of the coordinates, which depend on $n$. The minimizing geodesic between the two
places stays at distance at most $Ca_n$ from the axis, so by \eqref{eq:fermi} its length is at
least $(1-Ca_n^2)|\Delta s|$. Thus $\Delta t\ge(1-Ca_n^2)|\Delta s|$, and
\[
  \nu_n\Delta v=\Delta t+\Delta s\ge-Ca_n^2|\Delta s|,\qquad
  \mu_n\Delta u=\Delta t-\Delta s\ge-Ca_n^2|\Delta s| .
\]
Since $a_n^2=\mu_n\nu_n$, we get $\Delta v\ge-C\mu_n|\Delta s|$ and
$\Delta u\ge-C\nu_n|\Delta s|$. In the limit $v\le v'$. Also $S(P,P')\ge0$. If $v<v'$, then
$u'-u\ge c_{v,v'}(\zeta,\zeta')$ by (1). If $v=v'$, then $\zeta=\zeta'$, because
$m_{v,v}[\zeta,\zeta']=|\zeta-\zeta'|^2$. Moreover $\Delta s=\frac12(\nu_n\Delta v-\mu_n\Delta u)\to0$,
so $u\le u'$.

Now let $P\before P'$. Then $S_n(P_n,P_n')>0$ for large $n$. So $P_n$ and $P_n'$ are related by
$\before$ in one direction. If it were $P_n'\before P_n$ for infinitely many $n$, then $P'\le P$ by what we
have shown, which contradicts $P\before P'$.
\end{proof}

We also need the limits of light cones whose apex may go to infinity in the coordinates $(u,v,\zeta)$. In \cref{sec:collapse} the images of events outside the region have such light cones, and they are used to test whether the limit map is constant. Let $y_n$ be events whose times and places differ by at most $\beta/10$ from those
of $p_n$. They have coordinates as above, and by \eqref{eq:M} and \eqref{eq:Mbound} the coordinate $s$ is at
most the distance of the places in absolute value. So $|\nu_nv|=|t+s|\le\beta/5$. The coordinates $(u,v,\zeta)$ of $y_n$ need
not be bounded.

\begin{lemma}\label{lem:cones}
After passing to a subsequence there is a closed set $J\subseteq W$ such that, for $P_n\to P$ in
$W$, we have $P_n\before y_n$ for all large $n$ if $P$ is an interior point of $J$, and
$P_n\not\le y_n$ for all large $n$ if $P\notin J$. The set $J$ is empty, or all of $W$, or one of the
following.
\begin{enumerate}
\item $J=\{P:P\le Q\}$, and $y_n\to Q\in W$.
\item $J=\{h\le h_0\}$ for a constant $h_0$, where $h=v$ if $\nu>0$, and $h$ is a linear
function with a null gradient if $\nu=0$. The coordinates of $y_n$ are unbounded.
\end{enumerate}
Let $P\in\partial J$, and $P\ne Q$ in case (1). Then there are functions $H_n$ near $P$ that
converge in $C^1$ to a function $H$, such that $P'\le y_n$ if and only if $H_n(P')\ge0$ for large
$n$ and all $P'$ near $P$, and $dH(P)=\hat g(k,\cdot)$ for a future directed null vector $k$.
\end{lemma}

\begin{proof}
If $y_n$ stays bounded, its past converges to the past of a point. If it goes to infinity, the light cone flattens, and we show that its defining function, suitably rescaled, converges to a function of one coordinate.

If the coordinates of $y_n$ have a bounded subsequence, we may assume that $y_n\to Q$. Then
$Q\in W$, and (1) holds by \cref{lem:waveorder}. Near $P\in\partial J$, $P\ne Q$, take
$H_n=S_n(\cdot,y_n)$. If $H_n(P')\ge0$, then $P'\le y_n$ or $y_n\le P'$. The second is impossible for $P'$ near
$P$ and large $n$, since it would give $Q\le P$ in the limit, while $P\le Q$ and $P\ne Q$. The functions $H_n$
converge to $S(\cdot,Q)$ with all derivatives. The derivative
of the limit at $P$ is not zero: if $v_P<v_Q$, its $u$-component is $-(v_Q-v_P)$, and if
$v_P=v_Q$, then $\zeta_P=\zeta_Q$, $u_P<u_Q$ and the $v$-component is $-(u_Q-u_P)$, because
$m_{v,v_Q}[\zeta_Q,\zeta_Q]=O((v_Q-v)^2)$ by (1) of \cref{lem:waveorder}. It is null, since the
differential of $S_n(\cdot,y_n)$ is null on the light cone of $y_n$. It is negative on future
directed timelike vectors, along which $S(\cdot,Q)$ becomes negative.

Now suppose that the coordinates $(U_n,V_n,\omega_n)$ of $y_n$ have no bounded subsequence. For a compact set $K$ that is
the closure of a connected open set, either $K$ meets the past light cones of $y_n$ for
infinitely many $n$, or $K$ lies inside or outside of these pasts for all large $n$ in a
subsequence. If the second case holds for a sequence of sets $K$ that exhausts $W$, then $J$ is
empty or $W$. So we may assume that there are bounded events $P_n=(u,v,\zeta)$ on the past light
cones of $y_n$, and that $P_n\to P_\infty\in W$. In this proof $C'$ denotes constants that may also depend on the compact sets in question and, if $\nu>0$, on $\nu$, and
$o(1)$ is meant uniformly on them. Put $L_n=1+|U_n|+|V_n|$. From $S_n(P_n,y_n)=0$ and
\eqref{eq:Mbound}
\begin{equation}\label{eq:omega}
  |\omega_n|^2\le2|U_n-u||V_n-v|+C'\le 2L_n^2+C'L_n .
\end{equation}
So $L_n\to\infty$. The position of $y_n$ gives
$\mu_n|U_n|,\nu_n|V_n|,a_n|\omega_n|\le C\beta$. Dividing \eqref{eq:omega} by $L_n$ and multiplying by $\nu_n$ we also get
\begin{equation}\label{eq:nuomega}
  \frac{\nu_n|\omega_n|^2}{L_n}\le2\nu_n|V_n-v|\,\frac{|U_n-u|}{L_n}+o(1)\le C\beta+o(1).
\end{equation}
Put $H_n=S_n(\cdot,y_n)/L_n$, that is,
\[
  H_n(u,v,\zeta)=\frac{(U_n-u)(V_n-v)-M_n[\zeta,\omega_n]}{L_n},
\]
where $M_n=M_n(s,s_n,a_n\zeta,a_n\omega_n)$ with $s=\frac12(\nu_nv-\mu_nu)$, and $s_n$ belongs to $y_n$. Let $\partial_sM_n$ and $\partial_zM_n$ be the derivatives of the coefficients of $M_n$ in the first and in the third argument, and let
$M_n[\zeta,\omega;\xi,0]$ denote the bilinear form of $M_n$. Put $r_n=\sqrt{\nu_n/L_n}$ and $\tau_n=\sqrt{\mu_n/\nu_n}\le1$, so that $\mu_n/L_n=\tau_n^2r_n^2$ and $a_n/L_n=\tau_nr_n^2$. Then
\begin{align}
  \partial_uH_n&=-\frac{V_n-v}{L_n}+\tfrac12\tau_n^2\,\partial_sM_n[r_n\zeta,r_n\omega_n],\notag\\
  \partial_vH_n&=-\frac{U_n-u}{L_n}-\tfrac12\,\partial_sM_n[r_n\zeta,r_n\omega_n],\label{eq:gradH}\\
  \partial_\zeta H_n(\xi)&=-2M_n\Bigl[\frac{\zeta}{L_n},\frac{\omega_n}{L_n};\xi,0\Bigr]-\tau_n\,\partial_zM_n(\xi)[r_n\zeta,r_n\omega_n].\notag
\end{align}
The right sides depend on $y_n$ only through $s_n$, $a_n\omega_n$, $\tau_n$, $r_n$, $r_n\omega_n$ and the quotients of $1$, $U_n$, $V_n$ and $\omega_n$ by $L_n$. All these quantities are bounded, by \eqref{eq:omega}, \eqref{eq:nuomega} and the position of $y_n$, and we may assume that they converge. The forms $M_n$ converge with
their derivatives, and $s\to\nu v/2$, $a_n\zeta\to0$, $r_n\zeta\to0$ and $(u,v,\zeta)/L_n\to0$, uniformly on compact sets. Hence the differentials $dH_n$ converge uniformly on compact sets. The limit $\lambda=\lambda(v)$ depends on $v$ only, and not on $v$ if $\nu=0$. Since
$H_n(P_n)=0$ and $P_n\to P_\infty$, the functions $H_n$ converge in $C^1$ on compact sets to a function $H$ with $dH=\lambda$.

The differential $\lambda$ is not zero. Indeed, the first derivatives of the coefficients of $M_n$ are at most $C$. So by \eqref{eq:Mbound} and \eqref{eq:nuomega} it differs by at most $C\beta$ from the limit of the vectors $L_n^{-1}(-V_n,-U_n,2\omega_n)$, and $|U_n|+|V_n|=L_n-1$. So its Euclidean length in the coordinates is at least $\frac14$ if $\beta$ is small. If $\nu=0$, then $\lambda$ is constant and $H$ is an affine
function. If $\nu>0$, then $V_n$ is bounded, and $|\omega_n|^2\le C'L_n$ by \eqref{eq:omega}. So $V_n/L_n$, $\omega_n/L_n$ and $\tau_n$ tend to zero, and by \eqref{eq:gradH} so do the derivatives of $H_n$ in $u$ and $\zeta$. In this case $H$ is a function of $v$ alone, and its derivative has no zero.

In both cases $H$ is a function of one linear coordinate $e$ of $W$, with a derivative of
constant sign. Let $K$ be the product of a closed ball and a compact interval on which $e$ varies, such that $P_\infty$ is in the interior of $K$. Then $H$ is
positive on one of the two end faces of $K$ and negative on the other. For large $n$ the same holds for $H_n$, and the derivative of $H_n$ along the
interval has constant sign. So each point of $\{H_n\ge0\}\cap K$ is joined in this set to the positive end face by a segment, and the set is connected. It consists of the events of $K$ in the
past or in the future of $y_n$. These two sets are closed and disjoint, because $y_n\notin K$. Since
$P_n$ is in the past of $y_n$, the whole set is. Hence $P'\le y_n$ if and only if $H_n(P')\ge0$, for
$P'\in K$. Every compact subset of $W$ is contained in a set $K$ of this kind, so the lemma holds with $J=\{H\ge0\}$.

The differential of $S_n(\cdot,y_n)$ is null on the light cone of $y_n$, so $dH(P_\infty)$ is null
for $\hat g$. It is not zero, and it is not positive on future directed timelike vectors, since
such a vector is future directed and timelike for $-dt^2+h_Y$ as well when $n$ is large, and
moving a point of the past light cone of $y_n$ to its future leaves the past of $y_n$. So
$dH(P_\infty)=\hat g(k,\cdot)$ with $k$ future directed and null. The same holds at the other
points of $\partial J$, because $dH$ is constant along $\partial J$ in the coordinates $(u,v,\zeta)$, and
$dv$ is null everywhere.
\end{proof}

We call the sets $J$ \emph{limits of pasts}, and $k$, which is determined up to a positive factor, the
\emph{direction} of $J$ at $P$. If $Q\in J$ and $P\before Q$, then $P$ is an interior point of $J$. Indeed
$P\before Q'$ for some interior point $Q'$ of $J$ near $Q$, so all points near $P$ are strictly before
$y_n$ for large $n$. It follows that $R\le Q\in J$ implies $R\in J$, since $R$ is a limit of points
$R'\before R$, these satisfy $R'\before Q$, and $J$ is closed.

\begin{lemma}\label{lem:generators}
Let $J$ be a limit of pasts with direction $k$ at $P\in\partial J$, and let $\ell$ be the null geodesic
through $P$ in the direction $k$. If $Q\in J$ and $P\le Q$, then $Q\in\ell$. In case (2) of
\cref{lem:cones} $\ell\subseteq\partial J$, and $\partial J$ is determined by $P$ and $k$.
\end{lemma}

\begin{proof}
Let $Q\ne P$. By the preceding remark $P\not\before Q$, so $P$ and $Q$ lie on a null geodesic. Let $R$ be
between them. Then $R\in J$. If $R$ were an interior point of $J$, there would be a point $R'\in J$
with $R\before R'$, so $P\before R'$ and $P$ would be an interior point too. Thus the
segment from $P$ to $Q$ lies in $\partial J$. It is tangent at $P$ to the kernel of $dH(P)$, in which
the only null direction is that of $k$. The statement about case (2) is clear for a null hyperplane
in Minkowski space, and for $\{v=v_0\}$, on which the null geodesics are the lines with constant $\zeta$.
\end{proof}

Reversing time gives the same statements for \emph{limits of futures}. We describe their directions by future directed vectors too.

\section{Collapse forces constant curvature}\label{sec:collapse}

In this section we show that a region of $\st X$ can collapse only if the curvature of $X$ is constant on an open part of it.

\begin{theorem}\label{thm:collapse}
Let $X$ and $Y$ be connected closed Riemannian manifolds of dimension $d\ge2$. Let
$E=\{e_1,e_2,\dots\}$ be a dense set of events of $\st X$, no two of them lightlike related, and let
$\phi_n\colon\{e_1,\dots,e_n\}\to\st Y$ preserve strict comparisons. Let $p\before q$ be in
$E$. If the margin of $\phi_n(p)\before\phi_n(q)$ tends to zero for a subsequence, then $X$ has
constant sectional curvature on some nonempty open set of places of events strictly between $p$ and $q$.
\end{theorem}

For conformal immersions between Lorentzian manifolds of dimension at least three, Frances \cite[Theorems 1.2 and 1.3]{Frances12} describes what a
sequence can converge to. The limit is a conformal immersion, or constant, or locally a submersion onto a light ray, and in the
last two cases the source is locally conformal to a Ricci-flat metric. Here the maps $\phi_n$ are defined only on finite sets and preserve only the order, and the conformal map has to be constructed.

The main part of the proof is the following statement, which is used again in \cref{sec:constant}. For pairs $p_n\before q_n$ as in \cref{sec:wave}, let
$\chi_n$ be the map that assigns to $(u,v,\zeta)$ the event of $\st Y$ with these coordinates.

\begin{proposition}\label{prop:magnify}
Under the assumptions of \cref{thm:collapse}, after passing to a subsequence, there are pairs $p_n\before q_n$ of events of $\st Y$ that satisfy the assumptions of \cref{sec:wave}, with limit space $(W,\hat g)$, and two members of $E$ strictly between $p$ and $q$ such that the following holds.
Let $I$ be the set of events strictly between these two members. It is not empty, and there is a conformal diffeomorphism $F$ from $I$, with the metric $-dt^2+h_X$, onto an open subset of $(W,\hat g)$ that preserves and reflects $\before$. For every $z\in E\cap I$ and all large $n$ there is $P_n\in W$ with $\phi_n(z)=\chi_n(P_n)$, and $P_n\to F(z)$.
\end{proposition}

For the proof we choose a finite set $Z\subset E$ around a small region $O$ of $\st X$, and events $p_n$ and $q_n$ around the images of $Z$ whose Lorentzian distance is nearly as small as possible (\cref{fig:scales}). They are not the images of $p$ and $q$. In the coordinates of \cref{sec:wave}
the images of the events in $E\cap O$ converge. We show that the limit map $f$ satisfies the hypotheses of \cref{prop:extension}, which extends it to a continuous map on $O$, and the theorem of Hawking, King, McCarthy and Malament makes this map conformal.

\begin{figure}[ht]
\begin{tikzpicture}[font=\small,>=stealth]
 \begin{scope}[shift={(0,.25)}]
  \fill[gray!18] (0,.3)--(.25,.55)--(.5,.3)--(.75,.55)--(1,.3)--(1.25,.55)--(1.5,.3)--(1.75,.55)--(2,.3)
     --(2.6,.9)--(2,1.5)--(1.75,1.25)--(1.5,1.5)--(1.25,1.25)--(1,1.5)--(.75,1.25)--(.5,1.5)--(.25,1.25)--(0,1.5)--(-.6,.9)--cycle;
  \foreach \x in {0,.5,1,1.5,2} {\fill (\x,.3) circle (1.5pt); \draw[fill=white] (\x,1.5) circle (1.5pt);}
  \node at (1,.9) {$O$};
  \node at (1,-.75) {events of $\st X$};
 \end{scope}
 \draw[->] (3,1.1)--node[above]{$\phi_n$}(3.8,1.1);
 \begin{scope}[shift={(4.5,0)}]
  \draw[dashed,gray] (-.15,-.15)--(2.35,2.35);
  \draw[fill=gray!18] (0,0)--(2,2)--(1.86,2.14)--(-.14,.14)--cycle;
  \foreach \u/\v in {.04/.62,.16/.43,.3/.26,.45/.12,.6/.03}
    {\fill ({2*\v-.14*\u},{2*\v+.14*\u}) circle (.9pt);}
  \foreach \u/\v in {.4/.97,.55/.88,.7/.74,.84/.57,.96/.38}
    {\draw[fill=white] ({2*\v-.14*\u},{2*\v+.14*\u}) circle (.9pt);}
  \node[below right] at (0,0.05) {$p_n$}; \node[above left] at (1.86,2.1) {$q_n$};
  \node at (1,-.5) {images in $\st Y$};
 \end{scope}
 \draw[->] (7.3,1.1)--node[above]{$\chi_n^{-1}$}(8.1,1.1);
 \begin{scope}[shift={(9.7,0)}]
  \draw[fill=gray!18] (0,0)--(1.1,1.1)--(0,2.2)--(-1.1,1.1)--cycle;
  \foreach \u/\v in {.04/.62,.16/.43,.3/.26,.45/.12,.6/.03}
    {\fill ({1.1*(\v-\u)},{1.1*(\v+\u)}) circle (1.5pt);}
  \foreach \u/\v in {.4/.97,.55/.88,.7/.74,.84/.57,.96/.38}
    {\draw[fill=white] ({1.1*(\v-\u)},{1.1*(\v+\u)}) circle (1.5pt);}
  \node[right] at (.05,-.05) {$p_n$}; \node[right] at (.05,2.25) {$q_n$};
  \node[right] at (.62,.5) {$v$}; \node[left] at (-.62,.5) {$u$};
  \node at (0,-.5) {the same images in $W$};
 \end{scope}
\end{tikzpicture}
\caption{The two scales in the proof of \cref{prop:magnify}. Left: the lower and upper samples, which form the set $Z$, and the region $O$ between them. Middle: their images approach a light
ray, and $p_n,q_n$ is a pair around them whose Lorentzian distance is nearly minimal. Right: in the coordinates of \cref{sec:wave}
the pair stays fixed as $n\to\infty$, and the images converge.}
\label{fig:scales}
\end{figure}

We call the members of $E$ \emph{samples}. Any two samples are related by $\before$ or
spacelike separated. We pass to subsequences of $(\phi_n)$ freely.

The proof uses the hypothesis $d\ge2$ through the following observation. A function that depends on one
real parameter cannot be compatible with light cones in all directions, unless it is constant. Let
$\mathcal Y$ be a set of events and $z,z'$ events of $\st X$. We say that $\mathcal Y$ \emph{separates} $z$ and
$z'$ if there are samples $y,y'\in\mathcal Y$, both after or both before the events in question, such that $y$
is strictly related to $z$ and spacelike separated from $z'$, and $y'$ is strictly related to $z'$ and
spacelike separated from $z$.

\begin{lemma}\label{lem:sweep}
Let $z_0=(t_0,x_0)$ and $y_0=(t_1,x_1)$ be lightlike related events of $\st X$ with $x_1\ne x_0$, and suppose
that $x_1$ is not in the cut locus of $x_0$. Let $\mathcal Y$ be a neighborhood of $y_0$. In
normal coordinates at $x_0$ there are a nonempty open cone $\Delta=-\Delta$ in $\R\times\R^d$ and a neighborhood $V$ of
$z_0$ such that $\mathcal Y$ separates $z$ and $z'$ whenever $z,z'\in V$ and $z'-z\in\Delta$. Any two
events sufficiently close to $z_0$ have a common sample in $V$ that $\mathcal Y$ separates from
both.
\end{lemma}

\begin{proof}
Let $t_1>t_0$. For $x$ near $x_1$ put $G_x(t,w)=-t-d_X(w,x)$. This function is smooth near $z_0$, and its
differential at $z_0$ is $(\tau,\xi)\mapsto-\tau+\langle u_x,\xi\rangle$, where $u_x$ is the initial direction of the
geodesic from $x_0$ to $x$. We may assume that all events in $\mathcal Y$ are later than those near $z_0$. As $x$ varies near $x_1$, the vector $u_x$ takes all values in a
neighborhood of $u_{x_1}$ in the unit sphere. Since $d\ge2$, there is a unit vector $\xi$ orthogonal to
$u_{x_1}$, and there are $x,x'$ near $x_1$ with $\langle u_x,\xi\rangle>0>\langle u_{x'},\xi\rangle$. By continuity there are
a convex neighborhood $V$ of $z_0$ and an open cone $\Delta_+$ around $(0,\xi)$ such that $G_x$ increases and
$G_{x'}$ decreases strictly on segments in $V$ with directions in $\Delta_+$, and the same holds for all
places close to $x$ and $x'$. The event $z$ is strictly before $(s,x)$ if $s+G_x(z)>0$, and
spacelike separated from it if $s+G_x(z)$ is negative and small. So if $z'-z\in\Delta_+$, we find a sample
near $(s,x)$, with $s$ between $-G_x(z')$ and $-G_x(z)$, that is strictly after $z'$ and spacelike separated
from $z$. With $x'$ in place of $x$ we find one that is strictly after $z$ and spacelike separated
from $z'$. If $V$ is small, both are in $\mathcal Y$. Put $\Delta=\Delta_+\cup-\Delta_+$. For the last statement take a sample
near $z_0+\varepsilon(0,\xi)$ for a small $\varepsilon>0$. The case $t_1<t_0$ follows by reversing time.
\end{proof}

\begin{corollary}\label{cor:sweep}
In the situation of \cref{lem:sweep} let $t_1>t_0$, let $g$ be a real function on the samples near $z_0$, and
suppose that every sample $y\in\mathcal Y$ has a number $c(y)\in[-\infty,\infty]$ such that
$g(z)\le c(y)$ if $z\before y$, and $g(z)\ge c(y)$ if $z$ and $y$ are spacelike separated. Then $g$ is constant
near $z_0$.
\end{corollary}

\begin{proof}
If $\mathcal Y$ separates $z$ and $z'$, then $g(z)\le c(y)\le g(z')$ and
$g(z')\le c(y')\le g(z)$.
\end{proof}

We begin the proof of \cref{prop:magnify}, and choose a finite set of samples that will be used to
measure the size of the images. Let $\beta$ be the constant of \cref{sec:wave}. The time from
$\phi_n(p)$ to $\phi_n(q)$ is at most $\diam Y$ plus the margin, hence bounded. Choose samples
$p=p_0\before p_1\before\dots\before p_N=q$. If $N$ is large enough, there is one $i$ such that the time from
$\phi_n(p_{i-1})$ to $\phi_n(p_i)$ is less than $\beta/100$ for infinitely many $n$. We replace $p$ and
$q$ by $p_{i-1}$ and $p_i$. The margins still tend to zero. Now all samples between $p$
and $q$ have images whose times and places differ by less than $\beta/100$ from those of $\phi_n(p)$.

Choose an event strictly between $p$ and $q$, and translate time so that it is $(0,x_0)$. Choose $R>0$ so
small that the cylinder
\[
  D=[-20R,20R]\times\{x:d_X(x_0,x)\le20R\}
\]
consists of events strictly between $p$ and $q$, and $40R$ is less than the injectivity and convexity radii of $X$. Let $T$ be
the open ball of radius $R$ about $x_0$, and put $\eta=R/1000$. Choose a maximal subset of $T$ with mutual distances
at least $\eta/10$. For each point $x$ of this finite set choose two samples over $T$, a \emph{lower} one within
$\eta/100$ of $(-\eta,x)$ and an \emph{upper} one within $\eta/100$ of $(\eta,x)$, in time and in space. Let $Z$ be the set
of these samples. Two lower samples are spacelike separated, and so are two upper samples. Let $O$ be the set of
events that lie strictly between a lower and an upper sample.

\begin{lemma}\label{lem:slab}
\begin{enumerate}
\item $O$ is open and connected, contains $[-\frac\eta2,\frac\eta2]\times T$, and consists of events $(t,x)$ with
$|t|<2\eta$ and $d_X(x_0,x)<R+4\eta$. If $a,b\in O$, all events strictly between $a$ and $b$ are in $O$.
\item For $z\in O$ the set $O_z$ of events of $O$ that are spacelike separated from $z$ is connected.
\item If $w\in Z$ is spacelike separated from $z\in O$, there is a sample in $O_z$ strictly related to
$w$. Any two samples in a connected open set are joined by a finite chain of samples in it, in which successive
ones are strictly related.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $A(x)=\min_a(t_a+d_X(x_a,x))$ over the lower samples $a=(t_a,x_a)$, and
$B(x)=\max_b(t_b-d_X(x_b,x))$ over the upper ones. Then $O=\{(t,x):A(x)<t<B(x)\}$. Both functions are 1-Lipschitz. If
$x\in T$, some point of the chosen set is within $\eta/10$ of $x$, so $A(x)<-0.8\eta$ and $B(x)>0.8\eta$. Let
$O'=\{A<B\}$ be the projection of $O$. If $x\in O'$, there are $a$ and $b$ with
$d_X(x_a,x)+d_X(x,x_b)<t_b-t_a$. The same inequality holds on the minimizing geodesic from $x$ to $x_a\in T$. So $O'$ is connected, and since the
fibers of $O$ over $O'$ are intervals with continuous ends, $O$ is connected. The remaining
statements of (1) are clear.

The set $O_z$ consists of the events of $O$ over $O'\setminus\{x_z\}$ whose times are in the interval
$(t_z-d_X(x_z,x),t_z+d_X(x_z,x))$. This interval meets $(A(x),B(x))$, since
$A(x)\le A(x_z)+d_X(x_z,x)<t_z+d_X(x_z,x)$ and similarly for $B$. The set $O'\setminus\{x_z\}$ is connected because $d\ge2$, and (2)
follows as before.

For (3) let $w$ be a lower sample. Events slightly later than $w$ are strictly between $w$ and an upper
sample, and still spacelike separated from $z$. Locally any two samples have a common later
sample, and the last statement follows by covering a path.
\end{proof}

Let $\Sigma=Z\cup(E\cap O)$. For each $n$ such that $\phi_n$ is defined on $Z$, consider the pairs $\hat p\before\hat q$ of
events of $\st Y$, with times and places within $\beta/50$ of those of $\phi_n(p)$, such that
$\hat p\le\phi_n(w)\le\hat q$ for all $w\in Z$. Their Lorentzian distance is the square root of
the squared time difference minus the squared distance of their places. By the reverse triangle inequality it is at least the Lorentzian distance of
$\phi_n(a)$ and $\phi_n(b)$ for any lower sample $a$ and upper sample $b$ with $a\before b$. So the infimum $\lambda_n$ over all such pairs is
positive. It tends to zero, because $\phi_n(p)$ and $\phi_n(q)$ are such a pair, and the square of their
distance is at most the margin times a bounded factor. Let $(p_n,q_n)$ be a pair with Lorentzian distance less than
$(1+\frac1n)\lambda_n$ (\cref{fig:scales}). It satisfies the assumptions of \cref{sec:wave}, and the images of the samples in $D$ are within
$\beta/10$ of $p_n$ in time and space. We use the coordinates and the spacetime $W$ of that section. The square of the Lorentzian
distance of $p_n$ and $q_n$ in these units is $S_n(p_n,q_n)=1$.

If $p_n\le P\le q_n$ and $P=(u,v,\zeta)$, then $uv\ge\frac12|\zeta|^2$ and
$(1-u)(1-v)\ge\frac12|\zeta|^2$ by \eqref{eq:Sn} and \eqref{eq:Mbound}. Since $P$ is not earlier than $p_n$ and not later than $q_n$, this gives
$0\le u,v\le1$. So the images of the members of $\Sigma$ are bounded, and after
passing to a subsequence they converge. Let $f\colon\Sigma\to W$ be the limit. By \cref{lem:waveorder}\,(3), for $z,z'\in\Sigma$,
\begin{equation}\label{eq:fweak}
  z\before z'\Rightarrow f(z)\le f(z'),\qquad
  z,z'\text{ spacelike separated}\Rightarrow f(z)\not\before f(z').
\end{equation}
We also pass to a subsequence for which the pasts and the futures of $\phi_n(y)$ have limits $J^-(y)$ and
$J^+(y)$ as in \cref{lem:cones}, for every sample $y\in D$. Then, for $z\in\Sigma$,
\begin{equation}\label{eq:probe}
  z\before y\Rightarrow f(z)\in J^-(y),\qquad
  z,y\text{ spacelike separated}\Rightarrow f(z)\text{ is not an interior point of }J^-(y),
\end{equation}
and similarly for $J^+(y)$. If $y\before y'$, then $J^-(y)\subseteq J^-(y')$.

We have to show that $f(a)\before f(b)$ for all samples $a\before b$ in $O$. By \cref{lem:waveorder}\,(2) this can fail only if $f$ maps all samples between $a$ and $b$ into one null geodesic. We exclude this in three steps. Since the distance of $p_n$ and $q_n$ is nearly minimal, $f(Z)$ is not contained in one null geodesic
(\cref{lem:minimal}). If $f$ were constant on an open set, then $f(Z)$ would be contained in one (\cref{lem:corner,lem:notconstant}). The same would follow if $f$ mapped an open set into a null geodesic (\cref{lem:notray}).

\begin{lemma}\label{lem:minimal}
The set $f(Z)$ is not contained in one null geodesic of $W$. In particular it has more than one point.
\end{lemma}

\begin{proof}
Suppose that it is, and let $P$ and $P'$ be its first and last point on the geodesic. Choose
$P_-\before P$ and $P'\before P_+$ close to $P$ and $P'$. By \cref{lem:waveorder}\,(3) the events with coordinates
$P_-$ and $P_+$ are strictly before and after all $\phi_n(w)$, $w\in Z$, for large $n$. They are within
$\beta/50$ of $\phi_n(p)$ if $P_-$ and $P_+$ are close enough to $P$ and $P'$, because $P$ and $P'$ are limits of images of
samples in $Z$, which are within $\beta/100$ of $\phi_n(p)$, and $\mu_n$, $\nu_n$ and $a_n$ are bounded. The square of their
Lorentzian distance is $S_n(P_-,P_+)$ in our units and converges to $S(P_-,P_+)$, which is
as small as we like, since $S(P,P')=0$. But it is at least $(1+\frac1n)^{-2}$.
\end{proof}

For the second step we test $f$ with events outside the set on which it is constant. Suppose that $f$ is constant, with value $P$, on the samples in a neighborhood $V\subseteq O$ of
a sample $z$. A \emph{later probe} of $z$ is a sample $y\in D$ that is spacelike separated from $z$ and
strictly after some sample in $V$, and such that the event at the place of $y$ on the future light cone of $z$ is in the
interior of $D$. Earlier probes are defined by reversing time. If $y$ is a later probe, then
$P\in\partial J^-(y)$ by \eqref{eq:probe}. So either $\phi_n(y)\to P$, or $J^-(y)$ has a
direction at $P$. In the second case we call this the direction of $y$, and say that $y$ \emph{stays away} from $P$.

\begin{lemma}\label{lem:corner}
In this situation there is a null geodesic $\ell$ through $P$ such that every probe of $z$ that stays away from $P$ has the direction of $\ell$
at $P$.
\end{lemma}

\begin{proof}
Let $y$ be a later probe that stays away from $P$. Let $\mathcal Y$ be the set of events of $D$ that are strictly after $y$ and spacelike
separated from some event of $V$. Let $y'$ be a sample in $\mathcal Y$. It is strictly after some sample in $V$, so
$P\in\partial J^-(y')$. We have $J^-(y)\subseteq J^-(y')$. If $\phi_n(y')$ converged to $P$, then $J^-(y')$ would be the set
of events before $P$. Near $P$ this is asymptotic to a cone that contains no half-space, while $J^-(y)$ has a differentiable
boundary at $P$. So $y'$ stays away from $P$. The two boundaries are tangent at $P$, and $y'$ has the same direction as $y$. Moreover
$\mathcal Y$ is a neighborhood of the event $y_0$ at the place of $y$ on the future light cone of $z$.

Suppose now that there are two probes $y_1,y_2$ of $z$ that stay away from $P$ and have different directions $k_1$
and $k_2$. We obtain sets $\mathcal Y_1$ and $\mathcal Y_2$ as above, or their time reversals. Call two
samples near $z$ adjacent in the graph $\Gamma_0$ if they are strictly related, and adjacent in $\Gamma_i$, $i=1,2$, if $\mathcal Y_i$ separates them.
We claim that there is a finite set $K_0$ of samples in $V$, with at least two elements, on which all three graphs are connected.

Let $K\subset V$ be a small closed coordinate ball about $z$. By \cref{lem:sweep}, if $K$ is small, there is for each of the three graphs a nonempty open cone
$\Delta_i=-\Delta_i$ such that samples $w,w'\in K$ with $w'-w\in\Delta_i$ are adjacent. For $\Gamma_0$ take a cone of timelike vectors. For every $w\in K$ some vector in $\Delta_i$ points into the
interior of $K$, since $\Delta_i$ is open and symmetric. So there are a sample $\sigma_i(w)$ in the interior of $K$ and a
neighborhood $N_w$ of $w$ such that $\sigma_i(w)$ is adjacent in $\Gamma_i$ to all samples in $N_w\cap K$, for $i=0,1,2$. Cover $K$ by
finitely many sets $N_{w_1},\dots,N_{w_m}$. Let $K_0$ consist of all $\sigma_i(w_j)$ and of one sample in
$N_{w_j}\cap N_{w_l}\cap K$ for all $j,l$ for which this set is not empty. In $\Gamma_i$ all members of $K_0$ in
$N_{w_j}$ are adjacent or equal to $\sigma_i(w_j)$. The sets $N_{w_j}\cap K$ cover the connected set $K$, so $K_0$ is connected in $\Gamma_i$.

Let $\varepsilon_n$ be the maximal distance between the points $\phi_n(\sigma)$, $\sigma\in K_0$, in the coordinates $(u,v,\zeta)$. It is positive,
since strictly related samples have different images, and it tends to zero, since $f=P$ on $K_0$. Fix
$\sigma_0\in K_0$. After passing to a subsequence,
\[
  \frac{\phi_n(\sigma)-\phi_n(\sigma_0)}{\varepsilon_n}\longrightarrow f_1(\sigma)\in\R^{d+1}\qquad(\sigma\in K_0),
\]
and $f_1$ is not constant. Let $\sigma,\sigma'$ be adjacent in $\Gamma_i$ with $i\in\{1,2\}$. Say that $\mathcal Y_i$ consists of later events. There are samples $y,y'\in\mathcal Y_i$ with
$\sigma\before y$ and $\sigma'\before y'$, while $\sigma'$ and $y$ are spacelike separated, and so are $\sigma$ and $y'$. By \cref{lem:cones} there are
functions $H_n\to H$ in $C^1$ near $P$ with $H_n(\phi_n(\sigma))\ge0>H_n(\phi_n(\sigma'))$, and $dH(P)$ is a positive multiple of $\hat g(k_i,\cdot)$. Dividing the
difference by $\varepsilon_n$ gives $\hat g(k_i,f_1(\sigma)-f_1(\sigma'))\ge0$. Exchanging the roles of $\sigma$ and $\sigma'$ gives the opposite inequality. Since $K_0$ is
connected in $\Gamma_i$, the function $\hat g(k_i,f_1)$ is constant on $K_0$, for $i=1$ and for $i=2$.

Now let $\sigma\before\sigma'$. Then $S_n(\phi_n(\sigma),\phi_n(\sigma'))>0$. Let $g_n$ be the magnified metric. On the diagonal $S_n$ and its first derivatives vanish for every $n$, and
\[
  S_n(A,B)=-g_n(A)(B-A,B-A)+O(|B-A|^3)
\]
near $(P,P)$, where the constant in $O(\cdot)$ does not depend on $n$, because the third derivatives of $S_n$ are bounded. Put $A=\phi_n(\sigma)$ and $B=\phi_n(\sigma')$ and divide by
$\varepsilon_n^2$. As $g_n\to\hat g$ uniformly near $P$, the limit is $-\hat g_P(w,w)\ge0$ with $w=f_1(\sigma')-f_1(\sigma)$. So $w$ is causal or zero. It is orthogonal to the null vectors
$k_1$ and $k_2$. A causal vector orthogonal to a null vector is a multiple of it. Hence $f_1(\sigma')=f_1(\sigma)$. Since $K_0$ is connected in $\Gamma_0$, $f_1$
is constant, a contradiction.
\end{proof}

\begin{lemma}\label{lem:notconstant}
The map $f$ is not constant on the samples of any nonempty open subset of $O$.
\end{lemma}

\begin{proof}
Suppose that $f=P$ on the samples in a neighborhood $V\subseteq O$ of a sample $z$. If all probes of $z$ converge to $P$,
let $\ell=\{P\}$. Otherwise let $\ell$ be the null geodesic of \cref{lem:corner}. We claim that
\begin{equation}\label{eq:claim}
  f(w)\in\ell\quad\text{for every }w\in\Sigma\text{ that is spacelike separated from }z.
\end{equation}
The event $(t_z+d_X(x_z,x_w),x_w)$ is in the interior of $D$ and later than $w$. Samples slightly before it are later probes of
$z$ and strictly after $w$. Let $y$ be one of them. Similarly there is an earlier probe $y_*$ of $z$ strictly before $w$. So
$f(w)\in J^-(y)\cap J^+(y_*)$. For $y$ there are three possibilities. Either $\phi_n(y)$ converges to $P$, or it converges to another
point of $W$, which is on $\ell$ by \cref{lem:generators}, or it is unbounded and $J^-(y)$ is a half-space whose boundary $N$ contains
$\ell$ and depends only on $\ell$. The same possibilities exist for $y_*$, with the same $N$.

If both $\phi_n(y)$ and $\phi_n(y_*)$ converge, then $f(w)$ is between two points of $\ell$ and lies on $\ell$ by
\cref{lem:waveorder}\,(2). If $\phi_n(y_*)$ converges to $Q\in\ell$ and $\phi_n(y)$ is unbounded, then $Q\le f(w)\in J^-(y)$ and
$Q\in N$, so $f(w)\in\ell$ by \cref{lem:generators}. The case with $y$ and $y_*$ exchanged is the same. If both are unbounded, then
$f(w)$ is on both sides of $N$, that is, $f(w)\in N$. So \eqref{eq:claim} holds unless $f(w)\in N$ for this reason. In any case $f(w)\in N$ for all $w$ as in
\eqref{eq:claim}, if $N$ is defined. By \cref{lem:slab} such a $w$ is joined to a sample in $V\cap O_z$, whose image is $P$, by a chain of samples in $O_z$, in
which successive ones are strictly related. Two points of $N$ that are related by $\le$ lie on one of the null geodesics that generate $N$, by \cref{lem:generators}. So the images of
the whole chain lie on the generator $\ell$ through $P$. This proves \eqref{eq:claim}.

By \cref{lem:minimal} there is $w\in Z$ with $f(w)\notin\ell$. By \eqref{eq:claim} $w$ is strictly related to $z$. Let $z\before w$. The
other case follows by reversing time. Choose a ball $T'\subset T$ of radius $20\eta$ whose points have distance greater than $20\eta$ from the
places of $z$ and $w$, and let $V'=(-\frac\eta2,\frac\eta2)\times T'$. All events of $V'\subseteq O$ are spacelike
separated from $z$ and from $w$. So $f$ maps the samples in $V'$ into $\ell$.

We show that $f$ is constant on them. This is clear if $\ell=\{P\}$. Otherwise let $g(r)$ be the parameter of $f(r)$ on $\ell$, increasing to
the future. For a sample $y\in D$ with $w\before y$ let $c(y)$ be the supremum of the parameters of the points in
$\ell\cap J^-(y)$. If $r\before y$, then $g(r)\le c(y)$. We claim that all points of $\ell$ with parameter less than $c(y)$ are
interior points of $J^-(y)$. If $r$ and $y$ are spacelike separated, this gives $g(r)\ge c(y)$. To prove the claim, note first that
$P=f(z)\le f(w)$ and $f(w)\notin\ell$. A point of $\ell$ before $P$ is therefore strictly before $f(w)\in J^-(y)$, by
\cref{lem:waveorder}\,(2), and is an interior point of $J^-(y)$. Let $Q<Q'$ be points of $\ell$ with $Q'\in J^-(y)$, and suppose that $Q\in\partial J^-(y)$. By
\cref{lem:generators} $\ell$ has the direction of $J^-(y)$ at $Q$. If $J^-(y)$ is a half-space, then
$\ell\subseteq\partial J^-(y)$. If it consists of the events before a point $Q''$, then $Q\le Q'\le Q''$ and $Q\not\before Q''$, so $Q''\in\ell$ and no point of $\ell$ is
strictly before $Q''$. Both contradict the fact that $\ell$ contains interior points of $J^-(y)$.

Let $r_0=(t,x)\in V'$. The event $y_0=(t+d_X(x,x_w),x_w)$ is on its future light cone. It is in the interior of $D$ and strictly after $w$, since
$d_X(x,x_w)>20\eta$. So \cref{cor:sweep} applies with a neighborhood of $y_0$, and $g$ is constant near $r_0$. As $V'$ is connected,
$f$ has a constant value $P'\in\ell$ on the samples in $V'$.

Finally choose samples $z',z''\in V'$ whose places have distance at least $10\eta$. The argument for $z$ applies to both and gives sets $\ell'$ and $\ell''$, each a null geodesic through
$P'$ or $\{P'\}$, that contain the images of all $w'\in\Sigma$ that are spacelike separated from $z'$ or from $z''$, respectively. In
particular both contain $f(w)$, which is different from $P'$ because $f(w)\notin\ell$. So $\ell'=\ell''$ is the null geodesic through $P'$ and $f(w)$. The times
of $z'$, $z''$ and any $w'\in Z$ differ by less than $2\eta$, so every $w'\in Z$ is spacelike separated from $z'$ or from $z''$. Hence
$f(Z)\subseteq\ell'$, contrary to \cref{lem:minimal}.
\end{proof}

\begin{lemma}\label{lem:notray}
The map $f$ does not map the samples of any nonempty open subset of $O$ into one null geodesic.
\end{lemma}

\begin{proof}
Suppose that $f$ maps the samples in the open set $V\subseteq O$ into the null geodesic $\ell$. Let $y\in\Sigma$ be lightlike related to
an event of $V$. We claim that $f(y)\in\ell$. Say that $y$ is after this event, and suppose that $f(y)\notin\ell$. There is a sample
$v\in V$ with $v\before y$, so $f(v)\le f(y)$, and the points of $\ell$ before $f(v)$ are strictly before $f(y)$. For
samples $y'$ with $y\before y'$ we have $f(y)\in J^-(y')$. As in the preceding proof, the points of $\ell$ with parameter less than the
supremum $c(y')$ of $\ell\cap J^-(y')$ are interior points of $J^-(y')$. An event slightly later than $y$ at the same place is also
lightlike related to an event of $V$. By \cref{cor:sweep}, applied to these two events, $f$ is constant on the samples in an open
subset of $V$. This contradicts \cref{lem:notconstant}.

So $f$ maps the samples in the set $V_1$ of events of $O$ that are in $V$ or lightlike related to an event of $V$ into $\ell$. This set is
open, and we can repeat the argument. Let $V_\infty$ be the set of events of $O$ that are reached from $V$ by finitely many steps
between lightlike related events of $O$. Every event $(t,x)$ of $O$ has a neighborhood whose events are reached from it: going along a short geodesic and back changes the time by any small
amount, and one more step leads to any place near $x$ at the desired time. So $V_\infty$ is open and closed in $O$, and $V_\infty=O$. Finally every
$w\in Z$ is lightlike related to an event of $O$. If $w$ is a lower sample, take a place in $T$ at distance $\eta/2$ from that of $w$. The event at this place on the
future light cone of $w$ has time between $-0.6\eta$ and $-0.4\eta$ and is in $O$. By the claim with $V=O$ we get
$f(Z)\subseteq\ell$, contrary to \cref{lem:minimal}.
\end{proof}

\begin{proof}[End of the proof of \cref{prop:magnify}]
Let $a\before b$ be samples in $O$. If $f(a)\not\before f(b)$, then by \cref{lem:waveorder}\,(2) $f$ would map all samples between $a$ and $b$ into one null geodesic, or to one point if $f(a)=f(b)$. All events strictly between $a$ and
$b$ are in $O$, so this contradicts \cref{lem:notray}. Hence $f(a)\before f(b)$. With \eqref{eq:fweak}, $f$ satisfies the hypotheses of \cref{prop:extension} on $O$, with $M=W$. We
obtain a continuous injective map $F\colon O\to W$ that preserves and reflects $\before$. By invariance of domain it is open.

Choose samples $a\before b$ in $O$ so close to each other that $\{Q\in W:F(a)\le Q\le F(b)\}\subset F(O)$. Then $F$ maps the set $I$ of events strictly between
$a$ and $b$ bijectively to the set of events strictly between $F(a)$ and $F(b)$. Timelike curves between two events of such a set stay in it. So $F$ is an isomorphism of
the chronological orders of two strongly causal spacetimes of dimension $d+1\ge3$. By \cite{HKM76,Malament77} it is a smooth conformal isometry of $(I,-dt^2+h_X)$ onto an open subset of
$(W,\hat g)$. For $z\in E\cap I$ the coordinates of $\phi_n(z)$ converge to $f(z)=F(z)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:collapse}]
Let $I$ and $F$ be as in \cref{prop:magnify}. We show that $I$ is conformally flat. The vector field $\partial_u$ is parallel for $\hat g$, the Ricci tensor of $\hat g$ is a function $\rho(v)$ times $dv^2$, and the scalar curvature is
zero. If $d=2$, the Schouten tensor is $\rho(v)\,dv^2$. As $dv$ is parallel, the Cotton tensor vanishes. If $d\ge3$, the only components of the Weyl tensor $\mathcal W$, up to symmetry, are $\mathcal W(\partial_v,\partial_i,\partial_v,\partial_j)$, where $\partial_i$ are the coordinate fields of $\zeta$. If
$\mathcal W\ne0$ at a point, let $k=a\partial_u+b\partial_v+\xi$ be a null vector with $\mathcal W(k,\cdot,\cdot,\cdot)=0$, where $\xi$ is a combination of the $\partial_i$. Then $b\,\mathcal W(\partial_v,\partial_i,\partial_v,\partial_j)=\mathcal W(k,\partial_i,\partial_v,\partial_j)=0$ for all $i,j$, so $b=0$. As $k$ is null, $\xi=0$, and $k$ is a multiple of $\partial_u$. So exactly one null direction has this property. This condition is
conformally invariant, and the reflection in time at an event of $I$ is an isometry of $\st X$ that fixes the event and maps every null direction to a different one. So $\mathcal W=0$ on $I$.

The proof of \cref{lem:flat} is local, and shows that $X$ has constant sectional curvature on the set of places of events in $I$. This set is open and connected.
\end{proof}

\section{Spaces of variable curvature}\label{sec:inclusion}

In this section we prove \cref{thm:inclusion} if the curvature of $X$ is not constant.

\begin{proposition}\label{prop:variable}
Let $X$ and $Y$ be connected closed Riemannian manifolds of the same dimension $d\ge2$, and suppose that the sectional curvature of $X$ is not constant. If $\F(X)\subseteq\F(Y)$, then $X$ and $Y$ are similar.
\end{proposition}

We begin with a construction that does not use the curvature. Let $X$ and $Y$ have the same dimension $d\ge2$, and let $\F(X)\subseteq\F(Y)$. We may assume that both have diameter one. Choose a countable dense set $E=\{e_1,e_2,\dots\}$ of events
of $\st X$, no two of them lightlike related, and pairs $(a_i,b_i)$ in $E$ as in \cref{sec:criterion}. This is possible, since the events that are lightlike related to one of
finitely many events form a set without interior. As explained there, for every $n$ there is a map $\phi_n\colon\{e_1,\dots,e_n\}\to\st Y$ that preserves strict comparisons. We may assume that
$\phi_n(e_1)$ has time zero. By \cref{lem:chains}, which does not use the margins, we may pass to a subsequence such that $\phi_n(e)\to f(e)$ for every $e\in E$. Then \eqref{eq:weak}
holds, and for $p\before q$ in $E$ the margins of $\phi_n(p)\before\phi_n(q)$ converge to a number $m(p,q)\ge0$, which is positive if and only if $f(p)\before f(q)$.

Suppose that $m(p,q)>0$ for all $p\before q$ in $E$. Put $c_i=\frac12m(a_i,b_i)$. Given a finite subset of $E$, the restriction of $\phi_n$ for large $n$ satisfies (3) of
\cref{thm:criterion}. So $X$ and $Y$ are isometric. Hence \cref{prop:variable} follows from the next lemma.

\begin{lemma}\label{lem:margins}
If the curvature of $X$ is not constant, then $m(p,q)>0$ for all $p\before q$ in $E$.
\end{lemma}

\begin{proof}[Proof of \cref{lem:margins}]
Let $G$ be the open set of points of $X$ that have a neighborhood of constant sectional curvature, and let $U$ be the complement of its closure. If $U$ were empty, $G$ would be dense. On $G$ the gradient of the scalar curvature
$S$ vanishes, and all sectional curvatures are $S/(d(d-1))$. Both statements would hold on all of $X$ by continuity, and $X$ would have constant curvature. So $U$ is not empty, and $U\cup G$ is dense.

First let $p\before q$ be samples over $U$. Choose a sample $p'$ with $p\before p'\before q$ so close to $p$ that all events between $p$ and $p'$ are over $U$. No open subset of $U$ has constant curvature, so $m(p,p')>0$ by \cref{thm:collapse}. Hence
$f(p)\before f(p')\le f(q)$, and $m(p,q)>0$. So $f$ satisfies the hypotheses of \cref{prop:extension} on $\st U$, with $M=\st Y$, and extends to a continuous injective map $F\colon\st U\to\st Y$. By invariance of domain $F$ is open.

Suppose that $m(p,q)=0$ for some $p\before q$ in $E$. If $p\le p'\before q'\le q$ with $p',q'\in E$, then $m(p',q')=0$ too. So we may assume that $p$, $q$ and all events between them are over $U$, or that all are over $G$, and by what we have shown they are over $G$. Subdividing further, we may assume that the time from
$f(p)$ to $f(q)$ is less than the injectivity radius of $Y$. Let $V$ be the set of events strictly between $p$ and $q$. Since $f(p)\le f(q)$ and $f(p)\not\before f(q)$, the set $f(E\cap V)$ is contained in the null segment
from $f(p)$ to $f(q)$, that is, in $\{(t_*+r,\gamma(r)):0\le r\le r_*\}$ for a minimizing unit speed geodesic $\gamma$, where $r_*$ is less than the injectivity radius. Let $\ell$ be the closed subset
$\{(t_*+r,\gamma(r)):r\in\R\}$ of $\st Y$. If $r_*=0$, choose any $\gamma$.

We show that $f$ is constant on the samples in some nonempty open subset of $V$. Let $z_0=(t_0,x_0)\in V$. Choose a nonempty open set $U'\subseteq U$ that does not meet the cut locus of $x_0$. The events
$(t_0+d_X(x_0,x),x)$ with $x\in U'$ form a manifold of dimension $d\ge2$ in $\st U$, and $F$ is injective on it. So $F$ does not map it into the curve $\ell$. Hence there is an event $y_0$ in it with $F(y_0)\notin\ell$, and $F(y)\notin\ell$ for all $y$ in a neighborhood
$\mathcal Y\subseteq\st{U'}$ of $y_0$. For a sample $y\in\mathcal Y$ let $c(y)$ be the largest $r\in[0,r_*]$ with $(t_*+r,\gamma(r))\le F(y)$, or $-\infty$ if there is none. For a sample $z\in V$ let
$f(z)=(t_*+g(z),\gamma(g(z)))$. If $z\before y$, then $f(z)\le f(y)=F(y)$ and $g(z)\le c(y)$. Let $z$ and $y$ be spacelike separated, and suppose that $g(z)<c(y)$. Then $f(z)\le(t_*+c(y),\gamma(c(y)))\le F(y)$ and $f(z)\not\before F(y)$. By
\ref{M:corner} for $\st Y$, in the form proved there, $F(y)$ lies on the continuation of $\gamma$, so $F(y)\in\ell$, a contradiction. Hence $g(z)\ge c(y)$. By \cref{cor:sweep} $g$ is constant near $z_0$.

So there are an event $P$ of $\st Y$ and an open neighborhood $V'\subseteq V$ of $z_0$ with $f=P$ on the samples in $V'$. All events $y$ in some nonempty open subset $\mathcal Y'\subseteq\mathcal Y$ are strictly after some sample in $V'$ and spacelike separated from another.
If $y$ is a sample, this gives $P\le F(y)$ and $P\not\before F(y)$ by \eqref{eq:weak}. So $F$ maps $\mathcal Y'$ into the set of events $(t,x)$ with $t-t_P=d_Y(x_P,x)$, by continuity. This set has no interior, but $F$ is open. This contradiction proves the lemma, and with it \cref{prop:variable}.
\end{proof}

\section{Spaces of constant curvature}\label{sec:constant}

It remains to prove \cref{thm:inclusion} for $X$ of constant curvature. Rescaling $X$ changes neither the hypothesis nor the conclusion, so we may assume that the curvature $k$ of $X$ is $1$, $0$ or $-1$. We assume that $X$ is not similar to
a round sphere, and show that no region of $\st X$ collapses. The proof uses events that are reached by light along two shortest routes.

For $x\in X$ let $K(x)$ be the set of points of $X$ that are joined to $x$ by at least two minimizing geodesics.

\begin{lemma}\label{lem:cut}
Let $G$ be a unit speed geodesic of $X$ with $G(0)=x$, and let $a$ be the largest number for which $G$ is minimizing on $[0,a]$. Then $G(a)\in K(x)$, and $a\le\frac\pi2$ if $k=1$. Any two points of $X$ are joined by only finitely many minimizing geodesics.
\end{lemma}

\begin{proof}
Write $X=\tilde X/\Gamma$, where $\tilde X$ is $S^d$, $\R^d$ or $H^d$ and $\Gamma$ acts freely and properly discontinuously by isometries. Since $X$ is closed and is not a round sphere, $\Gamma\ne1$. If $k=1$, then $\Gamma$ is finite, and for $p,q\in S^d$ the vector
$\sum_{\gamma\in\Gamma}\gamma q$ is fixed by $\Gamma$. It is zero, because $\Gamma$ has no fixed point on the sphere. So $\langle p,\gamma q\rangle\ge0$ for some $\gamma$. Hence no distance in $X$ exceeds $\frac\pi2$.

Let $\tilde x$ be a lift of $x$. The minimizing geodesics from $x$ to a point $w$ correspond to the lifts of $w$ that are closest to $\tilde x$, since their distance from $\tilde x$ is less than $\pi$ if $k=1$. There are only finitely many. Let $\tilde G$ be the lift of $G$ with $\tilde G(0)=\tilde x$. For $s>a$, and $s<\pi$ if $k=1$, there is
$\gamma\in\Gamma$ with $d(\tilde x,\gamma\tilde G(s))<s$. By proper discontinuity one $\gamma$ has this property for a sequence of numbers $s$ that decreases to $a$. So $\gamma\ne1$ and $d(\tilde x,\gamma\tilde G(a))\le a$, and there are two closest lifts of $G(a)$.
\end{proof}

Suppose now that $\F(X)\subseteq\F(Y)$ and that $X$ and $Y$ are not similar. Let $E$, $\phi_n$ and $f$ be as in \cref{sec:inclusion}. By \cref{thm:criterion}, as in that section, there are $p\before q$ in $E$ with $m(p,q)=0$. Let $p_n$, $q_n$, $\chi_n$, $W$, $I$ and $F$ be as in
\cref{prop:magnify}. The spaces were normalized to diameter one in \cref{sec:inclusion}, but a change of scale of $X$ or of $Y$ has no influence on whether a margin tends to zero. Since $F$ preserves and reflects $\before$, and $e\le e'$ if and only if $e\before e''$ for all $e''$ with $e'\before e''$ near $e'$, it also preserves and reflects $\le$. After passing to a subsequence the events $p_n$ converge to an event with a time $t_*$, and the geodesics $\gamma_n$
converge to a unit speed geodesic $\gamma$ of $Y$. If $P_n\to P=(u,v,\zeta)$ in $W$, then
\begin{equation}\label{eq:axis}
  \chi_n(P_n)\to\hat\gamma(v):=\bigl(t_*+\tfrac12\nu v,\ \gamma(\tfrac12\nu v)\bigr).
\end{equation}
So the region $I$ collapses into a light ray if $\nu>0$, and to one event if $\nu=0$.

\begin{lemma}\label{lem:images}
Let $y$ be an event of $\st X$. After passing to a subsequence, which depends on $y$, there are events $y_n$ of $\st Y$ such that for every $e\in I$ and all $n$ that are large enough for $e$
\begin{enumerate}
\item $\chi_n(F(e))\before y_n$ if $e\before y$, and $y_n\before\chi_n(F(e))$ if $y\before e$,
\item $\chi_n(F(e))$ and $y_n$ are spacelike separated if $e$ and $y$ are.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $z_1,z_2,\dots$ be the samples in $I$. For every $j$ there is a sample $y^j$ close to $y$ such that each of $z_1,\dots,z_j$ that is strictly before $y$, strictly after $y$ or spacelike separated from $y$ is in the same relation to $y^j$. Let $y_n=\phi_n(y^j)$, where $j=j(n)$ tends to infinity so slowly that $\phi_n$ is
defined on $z_1,\dots,z_j$ and $y^j$. So the assertions hold for samples $e\in I$, with $\phi_n(e)$ in place of $\chi_n(F(e))$. If $e\in I$ and $e\before y$, choose a sample $e'\in I$ with $e\before e'\before y$. Then $\chi_n(F(e))\before\phi_n(e')\before y_n$ for large $n$ by
\cref{lem:waveorder}\,(3). The case $y\before e$ is similar. If $e$ and $y$ are spacelike separated, choose samples $e_-\before e\before e_+$ in $I$ that are spacelike separated from $y$. If $\chi_n(F(e))\le y_n$, then $\phi_n(e_-)\before y_n$, and if $y_n\le\chi_n(F(e))$, then $y_n\before\phi_n(e_+)$. For large $n$ neither is possible.
\end{proof}

We use this for events that are joined to $I$ by two light rays. Let $z=(t,x)\in I$ and $w\in K(x)$, and put $y=(t+d_X(x,w),w)$. If $G$ is a minimizing geodesic from $x$ to $w$, then the events $r=(t+s,G(s))$ with $0\le s<d_X(x,w)$ satisfy $r\le y$, and are limits both of events strictly before $y$ and of
events that are spacelike separated from $y$.

\begin{proposition}\label{prop:ray}
Suppose that $\nu>0$. Let $z=(t,x)\in I$, and let $\sigma_0$ be the direction at $x$ of the light ray that starts at $z$ and is mapped by $F$ to a line on which $v$ and $\zeta$ are constant. Then for every $w\in K(x)$ the geodesic with the initial direction $\sigma_0$ is minimizing from $x$ to $w$.
\end{proposition}

\begin{proof}
Let $y$ be as above, $y_n$ as in \cref{lem:images}, and $F(z)=(u_0,v_0,\zeta_0)$. Some event of $I$ is spacelike separated from $y$, so the times of $y_n$ are bounded, and we may assume that $y_n\to y_*$. By \eqref{eq:axis} and the lemma, $\hat\gamma(v(F(e)))\le y_*$ if $e\in I$ and $e\le y$, and
$\hat\gamma(v(F(e)))\not\before y_*$ if $e$ is a limit of events that are spacelike separated from $y$. Both apply to $z$.

Suppose first that $\hat\gamma(v)\before y_*$ for all $v<v_0$ close to $v_0$. Let $e\in I$ be close to $z$ with $v(F(e))<v_0$. Then $\chi_n(F(e))\before y_n$ for large $n$. So $e$ is not spacelike separated from $y$, and $e\le y$. By continuity this also holds for the events $(t+s,x_s)$ on the light ray in the direction $\sigma_0$, for small $s$. Thus
$d_X(x_s,w)\le d_X(x,w)-s$, and the geodesic with the initial direction $\sigma_0$ is minimizing from $x$ to $w$.

Otherwise there is $v_-<v_0$ with $\hat\gamma(v_-)\not\before y_*$. Suppose that the geodesic in the direction $\sigma_0$ is not minimizing to $w$. We take two minimizing geodesics from $x$ to $w$, and on the corresponding light rays from $z$ events $r_1,r_2\in I$ with the same small time difference to $z$. Let
$P_i=F(r_i)$. Since $r_i$ is not on the light ray in the direction $\sigma_0$, we have $v(P_i)>v_0$. In
\[
  \hat\gamma(v_-)\le\hat\gamma(v_0)\le\hat\gamma(v(P_i))\le y_*
\]
the first event is not strictly before the last. So the places of these four events are on one minimizing geodesic of $Y$, and the place $x_0$ of $\hat\gamma(v_0)$ is an interior point of it. It follows that the place $w_*$ of $y_*$ is not in the cut locus of $x_0$, and that $d_Y$ is smooth near $(x_0,w_*)$. Let $w_n$ be the place of $y_n$. In the coordinates $(s,z)$ of \cref{sec:wave} the functions
$L_n=d_Y(\cdot,w_n)$ converge near $x_0$ with all derivatives, and $\partial_sL_n(x_0)\to-1$.

We compare three points of $W$ over $v=v_0$. For $\zeta$ near $\zeta_0$ let $\psi_i(\zeta)=u(P_i)-c_{v_0,v(P_i)}(\zeta,\zeta(P_i))$, which is the largest $u$ with $(u,v_0,\zeta)\le P_i$. Then $\psi_i(\zeta_0)=u_0$, because $z\le r_i$ and $z\not\before r_i$. By the first variation formula the derivative of $\psi_i$ at
$\zeta_0$ is $2\langle\dot z_i(v_0),\cdot\rangle$ for the minimizer $z_i$ from $\zeta_0$ to $\zeta(P_i)$. If these derivatives were equal for $i=1,2$, then $P_1$ and $P_2$ would be on one null geodesic through $F(z)$. But $r_1$ and $r_2$ have the same time and are spacelike separated. So there is a vector $\xi$ with
$(d\psi_1-d\psi_2)(\xi)=1$ at $\zeta_0$. For small $\rho>0$ let
\[
  A_1=\bigl(\psi_1(\zeta_0+\rho\xi)-\rho^2,\,v_0,\,\zeta_0+\rho\xi\bigr),\ \,
  A_2=\bigl(\psi_2(\zeta_0-\rho\xi)-\rho^2,\,v_0,\,\zeta_0-\rho\xi\bigr),\ \,
  A_0=\bigl(u_0+\rho^2,\,v_0,\,\zeta_0\bigr).
\]
Since $A_i\before P_i$ for $i=1,2$ and $r_i\le y$, the events $F^{-1}(A_1)$ and $F^{-1}(A_2)$ are strictly before $y$. The event $F^{-1}(A_0)$ is on the light ray from $z$ in the direction $\sigma_0$, so it is not before $y$ by assumption, and it is spacelike separated from $y$. By \cref{lem:images} the function $t+L_n$ is less than the time of
$y_n$ at $\chi_n(A_1)$ and at $\chi_n(A_2)$ and greater at $\chi_n(A_0)$, for large $n$. Let $\Delta g=g(A_1)+g(A_2)-2g(A_0)$ denote the second difference of a function. Then $\Delta(t+L_n)<0$. By the definition of the coordinates
\[
  \Delta t=\tfrac12\mu_nB,\qquad \Delta s=-\tfrac12\mu_nB,\qquad \Delta z=0,\qquad\text{where } B=\Delta u=\rho+O(\rho^2).
\]
The places of $\chi_n(A_1)$ and $\chi_n(A_2)$ differ from that of $\chi_n(A_0)$ by $O(\mu_n\rho)$ in $s$ and by $O(a_n\rho)$ in $z$. By Taylor's formula
\[
  \tfrac12\mu_nB\,(1-\partial_sL_n)\le C\,(\mu_n^2+a_n^2)\rho^2,
\]
where $C$ does not depend on $n$ and $\rho$. Divide by $\mu_n$ and let $n\to\infty$. Since $a_n^2=\mu_n\nu_n$, we obtain $\rho+O(\rho^2)\le C\nu\rho^2$, which is false for small $\rho$.
\end{proof}

\begin{corollary}\label{cor:point}
$\nu=0$.
\end{corollary}

\begin{proof}
Suppose that $\nu>0$, and let $x$ and $\sigma_0$ be as in \cref{prop:ray}. Let $G$ be the geodesic with initial direction $\sigma_0$, and let $a$ be as in \cref{lem:cut}. A point of $K(x)$ is $G(s)$ for some $s\le a$ by \cref{prop:ray}. If $s<a$, there would be two minimizing geodesics from $x$ to $G(s)$, and $G$ would not be minimizing beyond $s$. So
$K(x)=\{G(a)\}$. By \cref{lem:cut} every geodesic from $x$ is minimizing until it reaches a point of $K(x)$. So infinitely many minimizing geodesics join $x$ to $G(a)$, which contradicts the same lemma.
\end{proof}

So $W$ is Minkowski space, with the interval $S(P,P')=(u'-u)(v'-v)-|\zeta'-\zeta|^2$. The next two lemmas describe the past of $y_n$ in the magnified region.

\begin{lemma}\label{lem:unbounded}
Let $z=(t,x)\in I$, $w\in K(x)$ and $y=(t+d_X(x,w),w)$, and let $y_n$ be as in \cref{lem:images}. Then no subsequence of $y_n$ has the form $\chi_n(Q_n)$ with $Q_n$ bounded.
\end{lemma}

\begin{proof}
Otherwise we may assume that $Q_n\to Q\in W$. Choose $r_1,r_2\in I$ on two light rays from $z$ to $y$, with the same time. These events are limits of events strictly before $y$, and $z$ is a limit of events that are spacelike separated from $y$. By \cref{lem:images} and \cref{lem:waveorder}\,(3) $F(z)\le F(r_i)\le Q$ and $F(z)\not\before Q$. By \cref{lem:waveorder}\,(2) $F(r_1)$ and $F(r_2)$ are on the null geodesic that is determined by $F(z)$ and $Q$. So $r_1$ and $r_2$ are related
by $\le$. But they are distinct and have the same time.
\end{proof}

\begin{lemma}\label{lem:halfspace}
Let $z,w,y$ be as in \cref{lem:unbounded}, let $G$ be a minimizing geodesic from $x$ to $w$, and let $m=(t+r,G(r))\in I$ with $0<r<d_X(x,w)$. Let $H$ be the null hyperplane of $W$ that contains $F(z)$ and $F(m)$. If $e\in I$ and $F(e)$ is strictly on the past side of $H$, then $e\le y$.
\end{lemma}

\begin{proof}
There are events of $I$ strictly before $y$ that converge to $m$. By \cref{lem:images} we find $P_n\to F(m)$ with $\chi_n(P_n)\le y_n$. We follow a causal curve from $\chi_n(P_n)$ to $y_n$ until the time $\beta/20$ has passed, or up to $y_n$ if this comes earlier, and call the event that we reach $b_n$. Since $\nu=0$, the event $\chi_n(P_n)$ is
close to $p_n$ for large $n$. So the times and places of $b_n$ and $p_n$ differ by less than $\beta/10$, and we may apply \cref{lem:cones} to $b_n$. Let $J$ be the limit of the pasts.

If $A\before F(m)$, then $\chi_n(A)\before\chi_n(P_n)\le b_n$ for large $n$, so $A\in J$. Hence $F(m)\in J$, and also $F(z)\in J$. If $e\in I$ is spacelike separated from $y$, then $\chi_n(F(e))\not\le y_n$ for large $n$. As $b_n\le y_n$, $F(e)$ is not an interior point of $J$. Since $z$ and $m$ are limits of such events, $F(z)$ and $F(m)$ are in $\partial J$. So $J$ is one of the sets (1) and (2) of \cref{lem:cones}.
Suppose that $J$ is the past of a point, so that the coordinates of $b_n$ are bounded. Then the time from $\chi_n(P_n)$ to $b_n$ tends to zero, because $\mu_n$ and $\nu_n$ do. So $b_n=y_n$ for large $n$, which contradicts \cref{lem:unbounded}. Hence $J$ is a half-space that is bounded by a null hyperplane. This hyperplane is $H$, since it contains $F(z)$ and $F(m)$, and there is only one null hyperplane that contains two
given distinct points of a null line.

If $F(e)$ is strictly on the past side of $H$, then $\chi_n(F(e))\before b_n\le y_n$ for large $n$. So $e$ is not spacelike separated from $y$. If we had $y\le e$, then $m\le e$ and $F(m)\le F(e)$, and $F(e)$ would not be strictly on the past side. So $e\le y$.
\end{proof}

The same holds with past and future exchanged. We combine the two statements for an event $y$ in which light from $I$ meets again, and an event $y'$ from which light reaches $I$ along two routes (\cref{fig:tworays}).

\begin{figure}[ht]
\begin{tikzpicture}[x=1.45cm,y=1.15cm,font=\small]
  \fill[gray!14] (-2,2)--(0,0)--(2,2)--(2,-1.75)--(-2,-1.75)--cycle;
  \fill[pattern=north west lines,pattern color=gray!55] (-2,-.8)--(-1.4,-1.4)--(.6,.6)--(2,-.8)--(2,2.35)--(-2,2.35)--cycle;
  \draw[dashed,gray] (-2,-1.75)--(-2,2.35) (2,-1.75)--(2,2.35);
  \draw (0,0)--(-2,2) (-1.4,-1.4)--(2,2) (-1.4,-1.4)--(-2,-.8) (2,-.8)--(.6,.6);
  \draw[line width=1.3pt] (0,0)--(.6,.6);
  \foreach \x/\y in {0/0,.3/.3,.6/.6,2/2,-2/2,-1.4/-1.4} {\fill (\x,\y) circle (1.7pt);}
  \node[below right=-1pt] at (0,0) {$z$}; \node[right=2pt] at (.3,.24) {$m$}; \node[above=3pt] at (.6,.6) {$z'$};
  \node[right] at (2,2) {$y$}; \node[left] at (-2,2) {$y$}; \node[below] at (-1.4,-1.4) {$y'$};
\end{tikzpicture}
\caption{The proof of \cref{prop:localmax}, drawn over a circle that is cut open along the dashed line. Light from $z$ meets again in $y$, and light from $y'$ meets again in $z'$. The past of $y$ is gray and the future of $y'$ is hatched. Together they cover a neighborhood of $m$. If a region around the light ray from
$z$ to $z'$ collapses to an event, the same is true in all dimensions.}
\label{fig:tworays}
\end{figure}

\begin{proposition}\label{prop:localmax}
Let $G$ be a unit speed geodesic of $X$, and let $a,b,\varepsilon>0$ be such that $G$ is minimizing on $[0,a]$ and on $[-b,\varepsilon]$, that $w=G(a)\in K(G(0))$ and $w'=G(-b)\in K(G(\varepsilon))$, and that $\varepsilon<a$. If the events $(t+r,G(r))$ with $0\le r\le\varepsilon$ are in $I$, then for $0<r<\varepsilon$ the function
$d_X(\cdot,w)+d_X(\cdot,w')$ has a local maximum at $G(r)$.
\end{proposition}

\begin{proof}
Let $z=(t,G(0))$, $m=(t+r,G(r))$, $z'=(t+\varepsilon,G(\varepsilon))$, $y=(t+a,w)$ and $y'=(t-b,w')$. The events $z,m,z'$ are lightlike related in pairs, and so are their images. So $F(z),F(m),F(z')$ are on one null line, and the null hyperplane that contains this line is the same for $z,m,y$ in \cref{lem:halfspace} and for $z',m,y'$ in the time-reversed statement.
Hence $e\le y$ or $y'\le e$ for all $e\in I$ with $F(e)\notin H$. These events are dense in $I$, so this holds for all $e\in I$.

Suppose that $d_X(p,w)+d_X(p,w')>a+b$ for points $p$ arbitrarily close to $G(r)$. As $p\to G(r)$, both $t+a-d_X(p,w)$ and $t-b+d_X(p,w')$ converge to $t+r$, and the first is less than the second. If $\tau$ is halfway between them, then the event $(\tau,p)$ is in $I$ for $p$ close to $G(r)$, and neither $(\tau,p)\le y$ nor $y'\le(\tau,p)$. This is a contradiction.
\end{proof}

\begin{proof}[End of the proof of \cref{thm:inclusion}]
Let $(t,x)\in I$, and let $G$ be a unit speed geodesic with $G(0)=x$. Choose $\varepsilon>0$ less than half the injectivity radius of $X$ such that the events $(t+r,G(r))$, $0\le r\le\varepsilon$, are in $I$. Let $a$ be the largest number for which $G$ is minimizing on $[0,a]$, and $b$ the largest number for which it is minimizing on
$[-b,\varepsilon]$. Then $a>\varepsilon$ and $b>0$. By \cref{lem:cut}, applied at $G(0)$ and at $G(\varepsilon)$, the hypotheses of \cref{prop:localmax} are satisfied, and $a\le\frac\pi2$ and $b+\varepsilon\le\frac\pi2$ if $k=1$.

Let $0<r<\varepsilon$. Since $G(r)$ is an interior point of the minimizing geodesic from $G(0)$ to $w$, only one lift of $w$ to $\tilde X$ is closest to a given lift of $G(r)$, and the others are farther away by a fixed amount. So near $G(r)$ the function $d_X(\cdot,w)$ is the distance from this lift in the space form $\tilde X$. The same is true for $w'$. Let $p$ be a point at a small distance $h>0$ from $G(r)$ in a direction orthogonal to $G$, which
exists since $d\ge2$. Then $p$, $G(r)$ and $w$ are the vertices of a triangle in the space form with a right angle at $G(r)$. With $A=a-r$, which is the distance from $G(r)$ to $w$, the distance $D$ from $p$ to $w$ satisfies
\[
  D^2=A^2+h^2,\qquad \cosh D=\cosh A\,\cosh h\qquad\text{or}\qquad \cos D=\cos A\,\cos h
\]
for $k=0$, $-1$ or $1$. In the last case $A<a\le\frac\pi2$, so $\cos A>0$. Hence $D>A$ in all three cases. In the same way $d_X(p,w')>b+r$, since $b+r<b+\varepsilon\le\frac\pi2$ if $k=1$. So $d_X(\cdot,w)+d_X(\cdot,w')$ is greater at $p$ than at $G(r)$, for all small $h$. This contradicts \cref{prop:localmax}, and $X$ and $Y$ are similar.
\end{proof}

For the round sphere $a=\pi$ and $b=\pi-\varepsilon$. Then $a-r$ and $b+r$ are greater than $\frac\pi2$, and both distances decrease. This agrees with \cref{thm:sphere}, in whose proof all orders over the round sphere are concentrated near one light ray.

\section{The round sphere}\label{sec:sphere}

We prove \cref{thm:sphere}. By \cref{lem:concentrate} every finite order over the round sphere occurs arbitrarily close to one great circle, with margins that are large compared with the effect of a change of the metric that vanishes to fourth order there. Let $h$ be the round metric of curvature one on the unit sphere
$S^d$, $d\ge2$, and let $C$ be a great circle. We write points of $S^d$ as
$x=(p,q)\in\R^2\oplus\R^{d-1}$, so that $C$ is given by $q=0$. For a time $t$ let
$e(t)=(\cos t,\sin t)$.

\begin{lemma}\label{lem:concentrate}
Let $P$ be a finite poset that occurs in $\st{S^d}$. There are a number $b>0$ and, for all large
$r$, placements $\phi_r$ of $P$ in $\st{S^d}$ such that
\begin{enumerate}
\item the places of any two events of $\phi_r(P)$ are joined by a minimizing geodesic on which
$|q|\le b^{-1}e^{-r}$, and
\item for any two of these events the time difference and the distance of the places differ by at least
$b\,e^{-2r}$.
\end{enumerate}
\end{lemma}

\begin{proof}
To an event $(t,(p,q))$ we assign the vector $(e(t),p,q)$ of $\R^2\oplus\R^2\oplus\R^{d-1}$, which is null for the
form $-|\cdot|^2+|\cdot|^2+|\cdot|^2$. For $r\ge0$ the linear map
\[
  (e,p,q)\mapsto(\cosh r\,e+\sinh r\,p,\ \sinh r\,e+\cosh r\,p,\ q)
\]
preserves the form. Divide the image by $D=|\cosh r\,e(t)+\sinh r\,p|$, which is at least
$\cosh r-\sinh r>0$. The result is $(e(t'),p',q')$ with $(p',q')\in S^d$. Choosing $t'$ continuously in $r$ with
$t'=t$ for $r=0$, we obtain diffeomorphisms $\Phi_r$ of $\st{S^d}$. They are conformal for $-dt^2+h$, because the metric is
induced by the form, the linear maps preserve the form, and rescaling null vectors by a function multiplies the
induced metric by the square of the function. They preserve the time orientation. So $\Phi_r$ preserves $\before$ and spacelike separation.

Let $\phi$ be a placement of $P$ with events $(t_i,x_i)$ and $x_i=(p_i,q_i)$. After a small perturbation we may assume that
$|p_i|<1$, that no two of the vectors $e(t_i)+p_i$ are parallel, and that
\[
  B_{ij}=x_i\cdot x_j-\cos(t_i-t_j)\ne0\qquad(i\ne j).
\]
Put $\phi_r=\Phi_r\circ\phi$, with events $(t_i',x_i')$ and factors $D_i\le e^r$. For fixed $\phi$ there is a constant $c>0$ with
$D_i\ge ce^r$ for large $r$, since $e(t_i)+p_i\ne0$. As $r\to\infty$, the places $x_i'$ converge to the points
$(e(t_i)+p_i)/|e(t_i)+p_i|$ of $C$, which are distinct and not antipodal. Their $q$-coordinates are at most $c^{-1}e^{-r}$. The points
on the minimizing geodesic between $x_i'$ and $x_j'$ are linear combinations of these two vectors with bounded coefficients, since
the distance of the two points stays away from $0$ and $\pi$. This proves (1). The form is preserved, so
\[
  \cos d(x_i',x_j')-\cos(t_i'-t_j')=\frac{B_{ij}}{D_iD_j},
\]
where $d$ is the distance of $h$. The cosine is 1-Lipschitz, and (2) follows.
\end{proof}

\begin{proof}[Proof of \cref{thm:sphere}]
Consider first the metrics $h_a=(1+a|q|^4)^2h$ on $S^d$, for $a>0$. They are real analytic, and since
\[
  h_a-h=2a|q|^4h+a^2|q|^8h,
\]
they converge to $h$ in $C^\infty$ as $a\to0$. Distances for $h_a$ are at least those for
$h$. Let $P$ occur in $\st{S^d}$ with the round metric, and let $\phi_r$ be as in \cref{lem:concentrate}. By (1) the distances between the places of $\phi_r(P)$ for $h_a$
exceed those for $h$ by at most a constant times $e^{-4r}$. By (2) this is less than all margins for large $r$. So related events stay related, spacelike
separated events stay spacelike separated, and $\phi_r$ is a placement of $P$ for $h_a$. Hence $\F(S^d)\subseteq\F(S^d,h_a)$.

The metrics $h_a$ and $h$ agree to third order along $C$, so $h_a$ has curvature one there. If its curvature were constant, $(S^d,h_a)$ would be isometric to the unit
sphere. But its volume is greater. So the curvature of $h_a$ is not constant. If $\F(S^d,h_a)=\F(S^d)$, then $(S^d,h_a)$ would be similar to the round
sphere by \cref{thm:main}, and its curvature would be constant. So the inclusion is strict.

Now let $M$ be any connected closed manifold of dimension $d$. Stereographic coordinates identify $S^d$ without a pole with
$\R^d$, and $h$ with $\rho^2|dy|^2$ for $\rho=2/(1+|y|^2)$. We may assume that $C$ is in the equator $|y|=1$. Choose coordinates $y$ on an
open subset of $M$ whose image contains the ball $|y|\le3$, and a smooth function $m\ge\rho$ on this ball that is equal to $\rho$ for
$|y|\le\frac32$ and at least $7$ for $|y|\ge2$. Let $h_M$ be a Riemannian metric on $M$ that is $m^2|dy|^2$ for $|y|\le3$ and flat on some
other open set. Its curvature is not constant, since it is one for $|y|<\frac32$.

Let $x$ and $x'$ be two points of $M$ with $|y|<\frac32$. A path from $x$ to $x'$ that leaves the ball $|y|\le\frac52$ crosses the shell
$2\le|y|\le\frac52$, so its length is at least $\frac72>\pi$. Any other path from $x$ to $x'$ is at least as long as the path in $S^d$ with the same coordinates, since $m\ge\rho$. So
the distance of $x$ and $x'$ is at least that of the corresponding points of $S^d$, and it is the same if these are joined by a minimizing geodesic on which $|y|<\frac32$.
By \cref{lem:concentrate}\,(1) this applies to all places of $\phi_r(P)$ for large $r$. So every poset in
$\F(S^d)$ occurs in $\st M$. The inclusion is strict by \cref{thm:main} as before.
\end{proof}

\section{Questions}\label{sec:questions}

\Cref{thm:main} says that two closed manifolds that are not similar are distinguished by a finite poset, but the proof gives no bound on its size in terms of the two manifolds, and by \cref{rem:nobound} there is no uniform bound. It would be interesting to have a bound in terms of the dimension, the curvature, the
injectivity radius and a distance between the two manifolds.

By \cref{thm:inclusion} the round sphere is, up to similarity, the only connected closed manifold of dimension $d\ge2$ whose finite orders can form a proper subset of those of another one of the same dimension. \Cref{thm:sphere} gives examples of metrics on every manifold that have all orders of the round sphere. We do not know a description of all such metrics. One can also ask what an inclusion $\F(X)\subseteq\F(Y)$ means if
$\dim X<\dim Y$. It holds if $X$ is similar to a subset of $Y$ with the distance of $Y$. We do not know what it implies in general.

The metrics in this paper do not depend on time, and the proof of \cref{thm:collapse} uses the reflections in time. We do not know whether a similar statement holds for spacetimes that are spatially closed but vary in time.

One can also ask for a description of the sets $\F(X)$ themselves. Brightwell, Henson and Surya \cite{BHS08} remark that no characterization of the finite orders over a circle is known.

\appendix
\section{A second proof of \texorpdfstring{\cref{thm:allevents}}{the theorem on all events}}\label{sec:variation}

The proof in \cref{sec:allevents} relies on the theorem of Hawking, King, McCarthy and Malament and on Obata's theorem, and it treats the
round sphere separately. The following proof uses neither theorem and makes no distinction of cases. An isomorphism need not preserve the
lines of rest, but over the sphere it can be replaced by one that does. To find such an isomorphism without knowing
the space, we vary it. The translations of $\st Y$ in time act on $\st X$ through the isomorphism, and we make the average rate at which they advance
the time of $\st X$ as small as possible. The minimum is attained at least by a limit, and there a sum of two squares has to vanish.

Let $X$ and $Y$ have the same dimension $d\ge2$. An \emph{order isomorphism} is a bijection between two of the spacetimes $\st X$ and $\st Y$ that preserves $\before$ in
both directions. We assume that there is one from $\st X$ to $\st Y$. We write $h$ for the metric of $X$ and also for that of $Y$, and $|v|$ for the
length of a tangent vector. Choose $\rho>0$ smaller than the injectivity radii of $X$ and $Y$. A \emph{short light ray} is a curve $s\mapsto(s,\gamma(s))$ on
an interval of length less than $\rho$, where $\gamma$ is a unit speed geodesic of $X$ or $Y$. Then $\gamma$ is minimizing. The distance is smooth for distinct
points that are closer than $\rho$. Its differential at $x$, as a function of $x$, is $h(v,\cdot)$, where $v$ is the final velocity of the unit speed minimizing geodesic that ends at $x$.

That an order isomorphism is continuous is easy to see. We first show that it is smooth.

\begin{lemma}\label{lem:regular}
Every order isomorphism $\Phi$ is a smooth diffeomorphism. The pullback of the metric under $\Phi$ is a positive multiple of the metric, and $\Phi$ preserves the time orientation.
\end{lemma}

\begin{proof}
The sets $\{r:p\before r\before q\}$ form a basis of the topology, so $\Phi$ is a homeomorphism. We have $p\le q$ if and only if $p\before r$ for all $r$ with
$q\before r$. So $\Phi$ preserves $\le$, and it takes lightlike related pairs to lightlike related pairs. If $p\le q$ are lightlike related and their places are closer than $\rho$, then the
events $r$ with $p\le r\le q$ form the short light ray from $p$ to $q$, by the case of equality in the triangle inequality. Hence $\Phi$ takes sufficiently short pieces of light rays to short light rays, and
changes the time along them by an increasing homeomorphism.

Fix an event $P=(t_0,x_0)$. The light rays that end at $P$ correspond to the unit vectors $v$ at $x_0$, their final velocities. The map that $\Phi$ induces on these directions is continuous, since the direction is
determined continuously by the event of the ray at a fixed small time before $P$. The inverse of $\Phi$ induces its inverse, so it is a homeomorphism between the unit spheres. To $v$ belongs the covector $\lambda_v=dt-h(v,\cdot)$ at $P$. The unit vectors $v$ for which $\lambda_v$ lies in a given proper subspace of
the cotangent space lie on a hyperplane of the tangent space, or there are none. Since $d\ge2$, they form a closed set without interior in the unit sphere. Put $n=d+1$. We can therefore choose successively $n+1$ light rays that end at $P$ such that any $n$ of their
covectors are linearly independent, and such that the same holds for their images, which end at $\Phi(P)$.

On the $i$th of these rays choose an event $Q_i$ shortly before $P$, and through $Q_i$ another short light ray $L_i(s)=(s,z_i(s))$ that has $Q_i$ in its interior. For events $p=(t,x)$ near $P$ let $u_i(p)$ be the last time $s$ with $L_i(s)\le p$. This is the solution $s$ of
\begin{equation}\label{eq:clock}
  t-s=d(x,z_i(s))
\end{equation}
near the time of $Q_i$. The derivative of $s+d(x,z_i(s))$ in $s$ is $1-h(w,\dot z_i)$, where $w$ is the initial velocity of the geodesic from $z_i(s)$ to $x$. It is positive, since the two rays are different. So $u_i$ is a smooth function near $P$, and at $P$
\begin{equation}\label{eq:du}
  \lambda_{v_i}=\bigl(1-h(w,\dot z_i)\bigr)\,du_i,
\end{equation}
where $v_i$ is the direction of the $i$th ray. We use $r_i=u_i$ for $1\le i\le n$ as coordinates near $P$. Then $u_{n+1}=H(r_1,\dots,r_n)$ for a smooth function $H$, and all partial derivatives $H_i$ of $H$ are nonzero near the coordinates $r^0$ of $P$.

Since $u_i$ is defined by the order, we can do the same at $\Phi(P)$ with the light rays $\Phi(L_i)$. This gives coordinates near $\Phi(P)$ and a function $G$ in place of $H$. Let $\varphi_i$ be the change of time that $\Phi$ makes along $L_i$. In the coordinates $\Phi$ is $(r_1,\dots,r_n)\mapsto(\varphi_1(r_1),\dots,\varphi_n(r_n))$, and
\[
  G(\varphi_1(r_1),\dots,\varphi_n(r_n))=\varphi_{n+1}(H(r)).
\]
Fix $i$ and choose $j\ne i$. The increasing function $\varphi_{n+1}$ is differentiable almost everywhere. Let $c$ be a number close to $H(r^0)$ where it is differentiable. Keep all coordinates except $r_i$ and $r_j$ at their values in $r^0$. For $r_i$ near $r^0_i$ let $r_j$ be the
solution of $H(r)=c$, which is a smooth function of $r_i$. At each of the resulting points $r$ differentiate the equation with respect to $r_i$ with $r_j$ fixed. The right side is differentiable, and $G$ can be solved for its $i$th argument. So $\varphi_i$ is differentiable at $r_i$, and
\[
  \varphi_i'(r_i)=\varphi_{n+1}'(c)\,\frac{H_i(r)}{G_i(\varphi_1(r_1),\dots,\varphi_n(r_n))}.
\]
Along the curve $H(r)=c$ the right side depends continuously on $r_i$, so $\varphi_i$ is of class $C^1$ near $r_i^0$. This holds for every $i\le n$ and at every event $P$, so $\Phi$ is of class $C^1$. If $\Phi$ is of class $C^k$, then so are the functions $\varphi_i$ and the right side as a function of $r_i$. Hence $\varphi_i$ is of class $C^{k+1}$ near $r_i^0$, and $\Phi$ is of class $C^{k+1}$. By induction $\Phi$ is smooth, and so is its inverse, which is an order isomorphism too.

The derivative of $\Phi$ takes tangent vectors of light rays to such vectors. The pullback of the metric therefore vanishes on all null vectors, so it is a multiple of the metric. It is nondegenerate, and $\partial_t$ is not mapped to a spacelike vector or to the past, since $\Phi$ preserves $\before$. So the factor is positive, and the time orientation is preserved.
\end{proof}

\begin{remark}\label{rem:local}
The proof is local, and it applies to any two strongly causal spacetimes of the same dimension at least three. There every event has arbitrarily small neighborhoods, contained in convex normal ones, such that causal curves between two events of the neighborhood stay in it.
In such a neighborhood the light rays between two events are unique, and $\le$ is the closure of $\before$. This replaces the description of $\le$ by $\before$ at the beginning of the proof, which can fail for distant events, for example in Minkowski space without the origin. Since $\Phi$ is a homeomorphism, it preserves $\le$ between events close to a given one, and so does its inverse. For $p$ and $q$ in a convex normal neighborhood let $\sigma(p,q)=g(w,w)$, where $g$ is the metric and $w$ is the initial velocity of the geodesic from $p$ to $q$ that is parametrized by $[0,1]$. This is a smooth function that is negative, zero or positive if the geodesic is timelike, null or spacelike.
In place of \eqref{eq:clock} one has the equation $\sigma(L_i(s),p)=0$. Its derivative in $s$ is not zero, because two null vectors that are not proportional are not orthogonal, and its
differential in $p$ is a multiple of the covector that belongs to the light ray from $L_i(s)$ to $p$. The rest is unchanged. This proves the theorem of Hawking, King, McCarthy and Malament in the form in which we use it, in the first proof of \cref{thm:allevents} and in \cref{sec:collapse}: a bijection that preserves $\before$ in both directions is a smooth conformal isometry.
\end{remark}

We now turn to the fields that take the place of $K$ in the first proof. Let $t'$ be the time of $\st Y$. An order isomorphism $\Phi\colon\st X\to\st Y$ gives a field $K_\Phi=(D\Phi)^{-1}\partial_{t'}$ on $\st X$. Let $\mathcal O$ be the set of these fields, and let $V$ be the vector space that they span. We write a field as $K=(a,b)$, with a function $a$ and a vector $b(t,x)$
tangent to $X$ at $x$, so that $K=a\,\partial_t+b$. The members of $V$ are smooth. For $K\in V$ there is a family $F_\sigma$ of order automorphisms of $\st X$ with $F_0=\mathrm{id}$ and velocity $K$ at $\sigma=0$, such that $F_\sigma(p)$ and $F_\sigma^{-1}(p)$ depend smoothly on $(\sigma,p)$. For $K_\Phi$ this is $\Phi^{-1}T_\sigma\Phi$, where $T_\sigma$ is
the translation of $\st Y$ by the time $\sigma$. For sums compose the families, and for multiples change the parameter by a factor.

\begin{lemma}\label{lem:transport}
Let $K=(a,b)\in V$, and let $\gamma$ be a unit speed geodesic of $X$, defined on $\R$. For fixed $t$ the numbers
\begin{equation}\label{eq:transport}
  a(t+r,\gamma(r))-h\bigl(b(t+r,\gamma(r)),\dot\gamma(r)\bigr),\qquad
  a(t-r,\gamma(r))+h\bigl(b(t-r,\gamma(r)),\dot\gamma(r)\bigr)
\end{equation}
do not depend on $r$. For all tangent vectors $v$ of $X$ we have
\begin{equation}\label{eq:gradient}
  da(v)=h(\partial_tb,v).
\end{equation}
\end{lemma}

\begin{proof}
It is enough to compare the first number at $r=0$ and at a small $r>0$. The events $p=(t,\gamma(0))$ and $q=(t+r,\gamma(r))$ are lightlike related, and so are $F_\sigma(p)$ and $F_\sigma(q)$. So the distance of their places equals the difference of their times. The derivatives of the two sides at $\sigma=0$ are $h(b(q),\dot\gamma(r))-h(b(p),\dot\gamma(0))$ and $a(q)-a(p)$. This is the first
statement for the first number. For the second number apply it to the reversed geodesic. Now differentiate the two numbers in $r$ at $r=0$ and add the results. The terms $\partial_ta$ and $h(\nabla_vb,v)$ cancel, where $v=\dot\gamma(0)$, and $2\,da(v)-2h(\partial_tb,v)=0$ remains.
\end{proof}

For $K=(a,b)\in V$ put
\[
  \|K\|=\max_{x\in X}\bigl(|a(t,x)|+|b(t,x)|\bigr).
\]
This does not depend on $t$. Indeed $|a|+|b|$ is the maximum of $|a-h(b,v)|$ over the unit vectors $v$, and by \eqref{eq:transport} the values of $a-h(b,v)$ at one time are the same as at any other time, since every unit vector is $\dot\gamma(r)$ for some $\gamma$ when $r$ is given. So $\|\cdot\|$ is a norm on $V$, and a field in $V$ that
vanishes at one time is zero.

\begin{lemma}\label{lem:finite}
The space $V$ has finite dimension.
\end{lemma}

\begin{proof}
Given an event $P$, take the light rays $L_1,\dots,L_{n+1}$ and the coordinates $r_i$ from the proof of \cref{lem:regular}, where only the rays in $\st X$ are needed. Choose two events of each $L_i$, one before $Q_i$ and one after it. Let $B$ be a box around $r^0$ in these coordinates, so small that $H$ is defined on $B$ with $H_i\ne0$ for all $i$, and that for $r\in B$ the numbers $r_i$ and $H(r)$ lie between the times of the two events of the respective ray. This choice does not depend on $K$. Suppose that $K\in V$ vanishes at these events, and that at $P$ the components of $K$ in the coordinates $r_i$ and their first derivatives vanish. These are finitely many linear conditions on $K$. We show that they imply
that $K=0$ on $B$. Finitely many such boxes cover $\{0\}\times X$. So finitely many linear conditions imply that $K$ vanishes at the time $0$, and then $K=0$. This proves the lemma.

Let $F_\sigma$ be a family with velocity $K$. An event between the two chosen events of $L_i$ is mapped by $F_\sigma$ to an event on the short light ray between their images. Its place is determined by its time and by the two images, which move with velocity zero at $\sigma=0$. So $K(L_i(s))=k_i(s)\,\dot L_i(s)$ with a function $k_i$. For $p$ in $B$ the events $F_\sigma(L_i(u_i(p)))$ and $F_\sigma(p)$ are lightlike related.
Differentiating this as in \eqref{eq:clock} and \eqref{eq:du} at $p$ instead of $P$, we find $du_i(K)=k_i(u_i)$ on $B$. In the coordinates $r_i$ the components of $K$ are therefore $k_i(r_i)$ for $1\le i\le n$, and
\[
  \sum_{l=1}^nH_l(r)\,k_l(r_l)=k_{n+1}(H(r)).
\]
Fix $i$, choose $j\ne i$, and let $r_l=r_l^0$ for all $l\ne i$. Then $k_l(r_l)=k_l'(r_l)=0$ for $l\ne i$. The derivatives of the equation in the directions $j$ and $i$ are
\[
  H_{ij}k_i=k_{n+1}'(H)\,H_j,\qquad H_{ii}k_i+H_ik_i'=k_{n+1}'(H)\,H_i .
\]
So $k_i$ satisfies the linear differential equation $k_i'=(H_{ij}/H_j-H_{ii}/H_i)\,k_i$ on the whole $i$th side of $B$. Since $k_i(r_i^0)=0$, it vanishes there. This holds for every $i$, and $K=0$ on $B$.
\end{proof}

Next we define the mean of a field in $V$ over long times and look for the least one. The translation $S_sK(t,x)=K(t+s,x)$ takes $K_\Phi$ to the field of $\Phi$ composed with a translation of $\st X$. So the $S_s$ preserve $\mathcal O$ and $V$, and they form a one-parameter group of linear isometries of $V$. Since $V$ has finite dimension, finitely many components of the values of $K$ at suitable events are linear coordinates on $V$. For $S_sK$ they are smooth functions of $s$. So the group is differentiable, and $\partial_tK\in V$ for all $K\in V$. We write $DK=\partial_tK$.

If $D(DJ)=0$, then $S_sJ=J+s\,DJ$. Since this is bounded in $s$, we have $DJ=0$. So $\ker D\cap DV=0$, and $V=\ker D\oplus DV$. By \eqref{eq:gradient} the function $a$ of a field in $\ker D$ is constant. For $K\in V$ let $m(K)$ be this constant for the component of $K$ in $\ker D$. So for every $K=(a,b)\in V$ there is $J=(j,\cdot)\in V$ with
\begin{equation}\label{eq:mean}
  a=m(K)+\partial_tj .
\end{equation}
In particular $m(K)$ is the mean of $a(\cdot,x)$ over long times, for every $x$.

There are $s_l\to\infty$ for which $S_{s_l}$ converges to the identity. To see this, let $S_{n_l}$ be a convergent subsequence of $S_1,S_2,\dots$ with $n_{l+1}-n_l\to\infty$, and put $s_l=n_{l+1}-n_l$. So if a monotone function of the time $t$ is a continuous function of $S_tK_1,\dots,S_tK_k$ for some $K_1,\dots,K_k\in V$, then its value at $t$ is the limit of its values at $t+s_l$, and it is constant. We call this
the \emph{recurrence} of the translations.

Let $C\subseteq V$ be the closed cone of the fields with $a\ge|b|$ everywhere. It contains $\mathcal O$, since $K_\Phi$ is timelike and future directed by \cref{lem:regular}. If $K\in C$ and $m(K)\le0$, then $\partial_tj\ge0$ in \eqref{eq:mean}. By recurrence $j(\cdot,x)$ is constant for every $x$. So $a=m(K)\le0$, hence $a=0$ and $b=0$. Thus $m$ is positive on $C\setminus\{0\}$, and by compactness of the unit sphere of $V$ there is $\delta>0$ with $m(K)\ge\delta\|K\|$ on $C$.
It follows that $m$ attains its minimum on the closure $\overline{\mathcal O}$. At this stage we only know that the minimizing field belongs to the closure.

\begin{lemma}\label{lem:stationary}
Let $K\in\overline{\mathcal O}$ be a field at which $m$ is least. Then $K=(\alpha,B)$ with a constant $\alpha\ge0$ and a vector field $B$ on $X$ that does not depend on time.
\end{lemma}

\begin{proof}
Let $F_\sigma$ be a family of order automorphisms with velocity $E\in V$ as above. The pullback $F_\sigma^*K_\Phi=(DF_\sigma)^{-1}(K_\Phi\circ F_\sigma)$ is the field of $\Phi\circ F_\sigma$. So $F_\sigma^*$ preserves $\mathcal O$, hence $V$ and $\overline{\mathcal O}$. The function $\sigma\mapsto m(F_\sigma^*K)$ has a minimum at $\sigma=0$. The values of $F_\sigma^*K$ at each event depend smoothly on $\sigma$, so $F_\sigma^*K$ is differentiable in $V$ by the same coordinates. Its derivative at $\sigma=0$ is the Lie bracket $[E,K]$, so $[E,K]\in V$ and $m([E,K])=0$.

We apply this to $E=DK=(\partial_ta,\partial_tb)$. By \eqref{eq:gradient} for $K$ and for $DK$, the time component of $[DK,K]$ is
\begin{align*}
  (\partial_ta)^2+da(\partial_tb)-a\,\partial_t^2a-d(\partial_ta)(b)
  &=(\partial_ta)^2+|\partial_tb|^2-a\,\partial_t^2a-h(\partial_t^2b,b)\\
  &=2\bigl((\partial_ta)^2+|\partial_tb|^2\bigr)-\partial_t\bigl(a\,\partial_ta+h(b,\partial_tb)\bigr).
\end{align*}
Since the bracket has mean zero, this is $\partial_tj$ for some $J=(j,\cdot)\in V$ by \eqref{eq:mean}. So at every place the function $a\,\partial_ta+h(b,\partial_tb)+j$ has the derivative $2((\partial_ta)^2+|\partial_tb|^2)\ge0$. By recurrence it is constant, and both squares vanish. Now $a$ and $b$ do not depend on time, and $a$ is constant by \eqref{eq:gradient}. It is not negative, because $K\in C$.
\end{proof}

It remains to remove $B$ and to read off the distances. Let $K=(\alpha,B)$ be as in \cref{lem:stationary}, and let $\Phi_l$ be order isomorphisms $\st X\to\st Y$ with fields $K_{\Phi_l}=(a_l,b_l)$ that converge to $K$. Write $\Phi_l(0,x)=(\tau_l(x),f_l(x))$. Distinct events at the time $0$ are spacelike separated, and so are their images. Hence
\begin{equation}\label{eq:slice}
  |\tau_l(x)-\tau_l(y)|<d_Y(f_l(x),f_l(y))\le\diam Y\qquad(x\ne y).
\end{equation}

We show that $B=0$. Let $M$ be the maximum of $|B|$, suppose that $M>0$, and choose $L$ with $LM>\diam Y$. Let $y_l$ be a point where $\tau_l+L|B|$ is greatest. Comparing it with a point where $|B|=M$, we see that $|B(y_l)|\ge M-\diam Y/L>0$. Let $\gamma$ be the unit speed geodesic that starts at $y_l$ in the direction of $B(y_l)$. By \eqref{eq:transport} the number
$h(B(\gamma(r)),\dot\gamma(r))$ does not depend on $r$. So $|B(\gamma(r))|\ge|B(y_l)|$ for all $r\in\R$, and the choice of $y_l$ gives $\tau_l(\gamma(r))\le\tau_l(y_l)$. It follows that $d\tau_l(B)=0$ at $y_l$. This means that the image of $B$ under $D\Phi_l$ at $(0,y_l)$ is orthogonal to $\partial_{t'}$. By \cref{lem:regular} $B$ is orthogonal to $K_{\Phi_l}$ there, that is, $h(b_l,B)=0$. Then
\[
  |B(y_l)|^2=h(B-b_l,B)\le\|K-K_{\Phi_l}\|\,|B(y_l)|,
\]
and $|B(y_l)|\to0$. This is a contradiction.

So $K=\alpha\,\partial_t$. Put $\varepsilon_l=\|K_{\Phi_l}-\alpha\,\partial_t\|$. Let $x\ne y$, and let $s=d_Y(f_l(x),f_l(y))+\tau_l(y)-\tau_l(x)$, which is positive by \eqref{eq:slice}. The event $(\tau_l(x)+s,f_l(x))$ is lightlike related to $\Phi_l(0,y)$ and later. So its preimage $(t,z)$ under $\Phi_l$ satisfies $t=d_X(y,z)$. The curve $\sigma\mapsto\Phi_l^{-1}(\tau_l(x)+\sigma,f_l(x))$ for $0\le\sigma\le s$ runs from $(0,x)$ to
$(t,z)$, and its velocity is $K_{\Phi_l}$. Integrating $|a_l-\alpha|+|b_l|\le\varepsilon_l$ along it we get $|t-\alpha s|+d_X(x,z)\le\varepsilon_ls$, and therefore
\[
  |d_X(x,y)-\alpha s|\le|d_X(x,y)-d_X(y,z)|+|t-\alpha s|\le\varepsilon_ls .
\]
Exchange $x$ and $y$ and add the two inequalities. The terms with $\tau_l$ cancel, and
\[
  |d_X(x,y)-\alpha\,d_Y(f_l(x),f_l(y))|\le\varepsilon_l\,d_Y(f_l(x),f_l(y)).
\]
After passing to a subsequence, $f_l$ converges on a countable dense subset of $X$ to a map $f$ with $d_X(x,y)=\alpha\,d_Y(f(x),f(y))$. So $\alpha>0$, and $f$ extends to a map $f\colon X\to Y$ with $d_Y(f(x),f(y))=\alpha^{-1}d_X(x,y)$ for all $x,y\in X$. It is injective and continuous. Its image is compact, and it is open by invariance of domain. So $f$ is onto, and $X$ and $Y$ are similar. This proves \cref{thm:allevents} again. Moreover $(t,x)\mapsto(t/\alpha,f(x))$ is an order isomorphism whose field is $\alpha\,\partial_t$, so the minimum of $m$ is attained by an isomorphism after all.

\section*{Use of AI and formal verification}
The author posed the questions, directed the investigation and chose the results to pursue. Most of the proofs and of the text were generated by AI systems, namely Claude (Anthropic) and models of OpenAI. These systems were also used to review the paper, and to a lesser extent so were Gemini (Google) and Grok (xAI). At the time of writing, no specialist in Lorentzian geometry has
checked the paper. The author takes full responsibility for its content.

\Cref{thm:main,thm:inclusion,thm:sphere,thm:allevents,thm:criterion,thm:collapse}, \cref{cor:equivalent}, \cref{prop:dimension,prop:support,prop:local,prop:extension,prop:variable} and \cref{lem:strict,lem:conformal,lem:chains,lem:regular}
also have proofs that were checked with the proof assistant Lean~4. These include all theorems of the paper. Some of the proofs differ from those given here, so not every argument in this paper has been checked in this way. For \cref{thm:allevents} the proof is that of Appendix~\ref{sec:variation}, where $C^2$ takes the place of smoothness.
In \cref{thm:sphere} the increase of the distances is compared directly with the margins of the placement, and in \cref{cor:equivalent} the volume is the Hausdorff measure. The theorem of Hawking, King, McCarthy and Malament has been checked for all strongly causal spacetimes of dimension at least three, by the method of \cref{rem:local}.

The proof of \cref{thm:inclusion} differs most. It uses the distance in place of the metric tensor where this is possible, and has only weaker or reformulated versions of the intermediate results in \cref{sec:wave,sec:collapse,sec:constant}.
For example, the limit space and the map in \cref{prop:magnify} are only shown to be of class $C^2$, \cref{lem:cones} is checked only in part, and \cref{lem:cut} not at all. The proof of \cref{thm:collapse} uses the symmetries of the order of the plane wave in place of the Weyl tensor.
The proofs are in the repository \url{https://github.com/elazarg/physical-memory}, and the file \texttt{papers/LEAN.md} there compares them with this paper. The file \texttt{FiniteCausalOrders/Statements.lean} states \cref{thm:main,thm:inclusion} and the first part of \cref{thm:sphere} with definitions that need only the library Mathlib. In place of variable curvature it says that a further order occurs.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}